\documentclass[12pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{booktabs,enumitem}
\usepackage[affil-it]{authblk}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[bottom]{footmisc}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Cyclic Proofs for ATL* and the Limits of Finite Axiomatization by State Substitution},
  pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ATL}{\mathsf{ATL}^{*}}
\newcommand{\ATLplain}{\mathsf{ATL}}
\newcommand{\CTL}{\mathsf{CTL}^{*}}
\newcommand{\LTL}{\mathsf{LTL}}
\newcommand{\Ag}{\mathsf{Ag}}
\newcommand{\Prop}{\mathsf{Prop}}
\newcommand{\coal}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\Pos}[1]{\mathsf{P}_{#1}}
\newcommand{\Neg}[1]{\overline{\mathsf{P}}_{#1}}
\newcommand{\SignedP}[2]{\mathsf{P}^{#1}_{#2}}
\newcommand{\Refute}{\mathsf{R}}
\newcommand{\Wop}{\mathbin{\mathsf{W}}}
\newcommand{\Mop}{\mathbin{\mathsf{M}}}
\newcommand{\NNF}{\operatorname{nnf}}
\newcommand{\Fin}{\operatorname{Fin}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\FE}{\operatorname{FE}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\body}{\operatorname{body}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\Forms}{\operatorname{Form}_{s}}
\newcommand{\Formp}{\operatorname{Form}_{p}}
\newcommand{\prop}{\mathrm{prop}}
\newcommand{\Act}{\mathrm{Act}}

\title{Cyclic Proofs for $\ATL$ and the Limits of\\
Finite Axiomatization by State Substitution}
\author{Zhenyu Sun}
\date{December 8, 2026}

\begin{document}
\maketitle

\begin{abstract}
A coalition strategy in full alternating-time temporal logic ($\ATL$) must meet
its path objective on every outcome, although the temporal witnesses may
differ from path to path. We construct a cut-free cyclic refutation calculus
in which each strategic label displays a formula of $\ATL$. Its annotation
records the history of a path derivative. Parallel safety and co-safety tests,
obtained from the logical Master Theorem for linear temporal logic, determine
the parity priorities along infinite proof traces. We prove soundness and
weak completeness over total concurrent game structures with perfect
information and pure perfect-recall strategies. From a finite-memory winning strategy we construct a finite cyclic proof if Refuter wins,
or a model with finitely many states and actions if Builder wins. We also prove that a theorem-sound Hilbert
calculus whose rule schemes admit only state substitution and have bounded
exposed temporal size cannot derive every validity. For a bound $k$, one such validity is
$\coal{\varnothing}X^{k+1}\top$. The same obstruction applies to calculi with
state-context congruence and positive monotonicity when the corresponding
reflexivity theorems are derivable.

\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Strategic objectives and main results}\label{subsec:intro-main}

In alternating-time temporal logic, $\coal{C}\psi$ asserts that coalition $C$
has one strategy under which every outcome satisfies $\psi$ \cite{AHK02}.
In the fragment $\ATLplain$, a coalition quantifier governs a single temporal
operator applied to state formulas. For example, until admits the unfolding
\[
  \coal{C}(\varphi U \theta)
  \;\equiv\;
  \theta \lor \bigl(\varphi\land\coal{C}X\coal{C}(\varphi U\theta)\bigr).
\]
Such unfoldings and one-step coalition rules enter the complete axiomatization
of $\ATLplain$ \cite{GvD06,Pau02}. In full $\ATL$, the objective may itself be a
Boolean combination of temporal requirements. A strategy can guarantee a
disjunction while allowing different outcomes to satisfy different disjuncts.
Conversely, two strategies witnessing separate conjuncts need not agree on a
first move. In both cases the compound objective is evaluated under one coalition strategy.

To do so we take a derivative of the path objective after each observed state.
The derivative records what remains to be satisfied. It does not by itself
record whether the required events recur. For example, $Fp$ is its own
derivative at every state where $p$ is false. We attach a finite record of
temporal progress to each derivative. Its update is deterministic, so the
coalition can compute it from the state history. Its acceptance condition is
tested separately on every infinite outcome. Throughout the paper the set of
agents is finite and nonempty.
\begin{maintheorem}[Residual-analytic cyclic completeness and finite-model property]
\label{thm:main-positive}
For every fixed finite nonempty agent set $\Ag$, the history-annotated cyclic
refutation calculus defined in Sections~\ref{sec:derivatives}--\ref{sec:cyclic}
is an effective cut-free cyclic proof system with finitely many rule schemes
for full $\ATL$ over
total, perfect-information concurrent game structures with pure perfect-recall
strategies. For every $\ATL$ state formula $\varphi$,
\[
  \models \varphi
  \quad\Longleftrightarrow\quad
  \bigl\{(\neg\varphi)^\sharp\bigr\}\text{ has a finite closed cyclic refutation},
\]
where $(\neg\varphi)^{\sharp}$ denotes the negation normal form of $\neg\varphi$
with strategic occurrences initialized to their canonical starting annotations.
The calculus also has the following properties.
\begin{enumerate}[label=(\alph*)]
\item Every strategic label in a derivation erases to an original-language
  residual $\coal{C}r$ or $\neg\coal{C}r$ drawn from an effective finite
  residual closure generated directly from the input syntax.
\item No inference rule contains an $\ATL$ validity test, a temporal
  satisfiability test, or an external automaton-emptiness check as a premise.
\item Every satisfiable $\ATL$ state formula is satisfied in a finite concurrent
  game structure with finitely many states and finitely many available actions
  per agent at every state.
\end{enumerate}
\end{maintheorem}

The second result concerns Hilbert rules whose variables range over state
formulas. Substitution can insert a new strategic formula at a variable,
but it preserves the number of temporal operators exposed beneath any
existing coalition quantifier. Section~\ref{sec:lower-bound} uses this
invariance to give an explicit validity that a bounded stock of such rules
cannot derive.
\begin{maintheorem}[Incompleteness of bounded rule schemes under state substitution]\label{thm:main-negative}
Let $\Ag$ be any fixed finite nonempty set of agents. Suppose $\mathsf{H}$ is a
Hilbert-style proof system whose rules are generated by a (possibly infinite)
family of rule schemes over state formulas of uniformly bounded exposed temporal
size $E \le k$, closed under simultaneous state substitution and theorem-level
uniform substitution.
\begin{enumerate}[label=(\alph*)]
\item If $\mathsf{H}$ is theorem-sound, then it does not derive the valid formula
  $w_k := \coal{\varnothing}X^{k+1}\top$. The same conclusion holds for the
  extension by arbitrary state-context congruence and syntactically positive
  state-context monotonicity, provided that the extended calculus is theorem-sound
  and derives the corresponding reflexivity formulas.
\item Consequently, no proof system generated by finitely many
  rule schemes over state formulas, theorem-level state substitution, arbitrary
  state-context congruence, and syntactically positive state-context
  monotonicity can be both theorem-sound and weakly complete for standard
  $\ATL$.
\end{enumerate}
\end{maintheorem}

\subsection{The two proofs}\label{subsec:intro-architecture}

A derivative removes one letter of the word of state tests along a path.
Strategy restriction and pasting lift this operation to a one-step strategic
unfolding (Lemma~\ref{lem:pasting}). To evaluate an infinite sequence of
unfoldings, we use the decomposition of Esparza, K\v{r}et\'insk\'y, and
Sickert \cite{EKS18,EKS20}. For each pair of candidate sets of temporal
subformulas, it gives conditions on the eventual persistence of safety tests
and the recurrence of successful co-safe tests. We update the tests for all
candidates in parallel, sharing each test among the pairs that use it.
The order in which events were last seen determines a parity priority
(Lemma~\ref{lem:ledger-lar}). The suffix language accepted at any reachable
record is exactly the language of its displayed derivative
(Proposition~\ref{prop:ledger-alignment}).

Two one-step coalition rules determine which obligations may have to hold
at a common successor. Proof search alternates Boolean expansion with
selection of such a rule. Every infinite branch of a closed refutation
must carry a trace whose largest recurring priority is odd. If the refuter
cannot enforce this condition, a finite-memory strategy for the other
player specifies the successors of a finite game structure. The construction
in Section~\ref{sec:cyclic} keeps track of the rule instance that selects
each successor, even when two instances have the same premise.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, every node/.style={align=center,inner sep=3pt},
  dep/.style={-{Stealth[length=1.8mm]},thin}]
  \node (der) at (-4.6,0) {Path derivatives\\and parity records};
  \node (row) at (0,0) {One-step rules\\and action tables};
  \node (cut) at (4.5,0) {Invariance under\\state substitution};
  \node (game) at (-2.2,-1.45) {Evaluation and proof-search games};
  \node (translation) at (4.5,-1.45) {Cutoff on derivations};
  \node (a) at (-2.2,-2.65) {Theorem~\ref{thm:main-positive}};
  \node (b) at (4.5,-2.65) {Theorem~\ref{thm:main-negative}};
  \draw[dep] (der) -- (game); \draw[dep] (row) -- (game);
  \draw[dep] (game) -- (a);
  \draw[dep] (cut) -- (translation); \draw[dep] (translation) -- (b);
\end{tikzpicture}
\caption{The temporal and one-step constructions meet in the proof of cyclic
completeness. The obstruction for bounded state-formula schemes follows independently from
the behavior of substitution.}\label{fig:architecture}
\end{figure}

For Theorem~\ref{thm:main-negative}, replace $\coal{C}\psi$ by $\bot$
whenever its path argument satisfies $e(\psi)>k$. This translation fixes every
rule scheme of ceiling at most $k$. It sends each substitution instance of
such a scheme to another instance of the same rule. It
therefore carries derivations to derivations, while sending $w_k$ to $\bot$.
The proof uses reflexivity when a cutoff erases the hole in a context and
leaves the same formula on both sides of an implication or equivalence.

\subsection{Related work}\label{subsec:intro-related}

Alur, Henzinger, and Kupferman introduced alternating-time temporal logic
\cite{AHK02}. Goranko and van Drimmelen gave a complete axiomatization and
a decision procedure for $\ATLplain$ \cite{GvD06}. For full $\ATL$, Schewe
proved that satisfiability is $\mathrm{2EXPTIME}$-complete \cite{Sch08}.
David's tableau decomposes path objectives into present and successor
requirements and checks eventualities on the tableau \cite{Dav15}. Our
proof certificates instead use an occurrence-sensitive parity condition on
finite derivation graphs. The two coalition rules we use are the rules for
coalition logic of C\^{i}rstea, Kupke, and Pattinson
\cite[Example~4.5(4)]{CKP11}.

The single-agent case provides a comparison with full computation tree logic
($\CTL$), where $\coal{\Ag}$ and $\coal{\varnothing}$ give existential and
universal path quantification. Reynolds gave a complete axiomatization
of $\CTL$ \cite{Rey01}, and Afshari, Leigh, and Men\'endez Turata constructed
a cyclic hypersequent calculus for it \cite{ALT23}. Our treatment draws on
evaluation games for the modal $\mu$-calculus \cite{NW96}, cyclic proofs
\cite{BS11,AL17}, and coalgebraic tableaux \cite{CKP11}. The temporal
component combines formula derivatives, in the sense of Brzozowski
\cite{Brz64}, with the logical Master Theorem \cite{EKS18,EKS20} and a
latest-appearance record \cite{GH82}.

Here analyticity refers to the finite closure of the input under annotated
residuals. These residuals may be Boolean combinations of source subformulas.
Deterministic progress information remains in the annotations, and proof
checking includes the global trace condition. Section~\ref{sec:examples}
illustrates the role of this information. Section~\ref{sec:discussion} bounds
the size of the annotation space, and Appendix~\ref{app:verification}
describes tests of the temporal construction on ultimately periodic words.
\section{Game semantics and strategy derivatives}\label{sec:derivatives}

\subsection{Formulas and concurrent games}
\label{subsec:syntax-semantics}

Fix throughout a finite nonempty set $\Ag$ of agents and a countably infinite
set $\Prop$ of propositional variables. The two-sorted language of $\ATL$
consists of \emph{state formulas} $\varphi$ and \emph{path formulas} $\psi$,
generated simultaneously by the grammar
\begin{equation}\label{eq:atl-grammar}
\begin{aligned}
  \varphi &::= p \;\mid\; \bot \;\mid\; \neg\varphi \;\mid\; (\varphi \land \varphi)
               \;\mid\; \coal{C}\psi,\\
  \psi    &::= \varphi \;\mid\; \neg\psi \;\mid\; (\psi \land \psi)
               \;\mid\; X\psi \;\mid\; (\psi U \psi),
\end{aligned}
\qquad (p \in \Prop,\; C \subseteq \Ag).
\end{equation}
We freely employ the standard Boolean abbreviations $\top := \neg\bot$,
$\xi \lor \zeta := \neg(\neg\xi \land \neg\zeta)$,
$\xi \to \zeta := \neg\xi \lor \zeta$, and
$\xi \leftrightarrow \zeta := (\xi \to \zeta) \land (\zeta \to \xi)$, together
with the dual temporal operators release
$\psi_1 R \psi_2 := \neg(\neg\psi_1 U \neg\psi_2)$, eventuality
$F\psi := \top U \psi$, and invariance $G\psi := \bot R \psi$. Throughout the
paper, empty conjunctions evaluate to $\top$ and empty disjunctions to $\bot$.

Converting a formula to \emph{negation normal form} (NNF) pushes classical
negation inward across Boolean connectives and temporal path operators via
De~Morgan's laws, $\neg X\psi \equiv X\neg\psi$, and the $U/R$ duality, while
retaining signed atomic propositions ($p, \neg p$), constants ($\top, \bot$),
and signed strategic occurrences ($\coal{C}\psi$ and $\neg\coal{C}\psi$, whose
internal path arguments are also in NNF). In concurrent games,
inability of $C$ to enforce $\psi$ does not imply ability of $\Ag \setminus C$
to enforce $\neg\psi$.

\begin{definition}[Concurrent game structure and $\ATL$ semantics]
\label{def:cgs}
A \emph{concurrent game structure} (CGS) over $\Ag$ and $\Prop$ is a tuple
\[
  \mathcal{M} = \bigl(S, (\Act_a(s))_{a \in \Ag,\, s \in S}, \delta, V\bigr),
\]
with the following components.
\begin{itemize}
\item $S \neq \varnothing$ is a set of states.
\item For each agent $a \in \Ag$ and state $s \in S$, $\Act_a(s) \neq \varnothing$
  is the set of actions available to $a$ at $s$.
\item $\delta$ assigns to each $s \in S$ and each joint action
  $\sigma = (\sigma_a)_{a \in \Ag} \in \prod_{a \in \Ag} \Act_a(s)$ a successor
  state $\delta(s, \sigma) \in S$.
\item $V : \Prop \to 2^S$ is a propositional valuation.
\end{itemize}
Action sets in general CGSs may be arbitrary nonempty sets, whereas the
countermodels constructed in Section~\ref{sec:cyclic} will have finite state
sets and finite action sets. For a coalition $C \subseteq \Ag$ and state
$s \in S$, write $\Act_C(s) := \prod_{a \in C} \Act_a(s)$ (a singleton containing
the empty tuple when $C = \varnothing$), and write
$\delta(s, a_C, a_{\Ag \setminus C})$ for the transition under complementary
coalition moves $a_C \in \Act_C(s)$ and
$a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s)$.

A \emph{path} is an infinite state sequence $\pi = s_0 s_1 s_2 \cdots \in S^\omega$
such that for every $i \ge 0$, $s_{i+1} = \delta(s_i, \sigma^{(i)})$ for some
joint action $\sigma^{(i)}$ at $s_i$. Write $\pi_i := s_i$ and
$\pi_{\ge i} := s_i s_{i+1} \cdots$. A (pure, perfect-recall) \emph{strategy}
for agent $a \in \Ag$ is a function $f_a : S^+ \to \bigcup_{s \in S}\Act_a(s)$
such that $f_a(s_0 \cdots s_k) \in \Act_a(s_k)$ for every finite nonempty state
history $s_0 \cdots s_k \in S^+$. A \emph{joint strategy} for $C \subseteq \Ag$
is an indexed family $f_C = (f_a)_{a \in C}$. From an initial state $s \in S$,
the \emph{outcome set} $\Out(s, f_C)$ consists of all paths
$\pi = s_0 s_1 \cdots$ with $s_0 = s$ such that for every $i \ge 0$, there
exists $a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s_i)$ with
$s_{i+1} = \delta\bigl(s_i, (f_a(s_0 \cdots s_i))_{a \in C}, a_{\Ag \setminus C}\bigr)$.
\end{definition}

Satisfaction of state formulas $\mathcal{M}, s \models \varphi$ and path
formulas $\mathcal{M}, \pi \models \psi$ is defined by simultaneous structural
induction. In addition to the Boolean clauses, we use the following clauses.
\begin{align*}
  \mathcal{M}, s \models \coal{C}\psi
  &\quad\Longleftrightarrow\quad
  \exists f_C \;\forall \pi \in \Out(s, f_C):\; \mathcal{M}, \pi \models \psi,\\
  \mathcal{M}, \pi \models \varphi
  &\quad\Longleftrightarrow\quad
  \mathcal{M}, \pi_0 \models \varphi
  \qquad (\varphi \text{ a state formula}),\\
  \mathcal{M}, \pi \models X\psi
  &\quad\Longleftrightarrow\quad
  \mathcal{M}, \pi_{\ge 1} \models \psi,\\
  \mathcal{M}, \pi \models \psi_1 U \psi_2
  &\quad\Longleftrightarrow\quad
  \exists k \ge 0:\; \mathcal{M}, \pi_{\ge k} \models \psi_2
  \text{ and } \forall i < k,\; \mathcal{M}, \pi_{\ge i} \models \psi_1.
\end{align*}
Evaluating a state subformula at $\pi_i$ starts a new strategic
quantification there, with histories beginning at $\pi_i$. A state
formula $\varphi$ is \emph{valid} ($\models \varphi$) if
$\mathcal{M}, s \models \varphi$ holds for every CGS $\mathcal{M}$ and every
state $s \in S$.

For a coalition $C\subseteq\Ag$ and a state formula $A$, define the one-step coalition modalities by
\begin{equation}\label{eq:one-step-modalities}
  \Pos{C}A := \coal{C}XA,
  \qquad
  \Neg{C}A := \neg\Pos{C}\neg A.
\end{equation}
Because memory is irrelevant over a single transition from $s$, these modalities
have the following action quantifiers.
\begin{equation}\label{eq:one-step-semantics}
\begin{aligned}
  \mathcal{M}, s \models \Pos{C}A
  &\quad\Longleftrightarrow\quad
  \exists a_C \in \Act_C(s)\;\forall a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s):\;
  \mathcal{M}, \delta(s, a_C, a_{\Ag \setminus C}) \models A,\\
  \mathcal{M}, s \models \Neg{C}A
  &\quad\Longleftrightarrow\quad
  \forall a_C \in \Act_C(s)\;\exists a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s):\;
  \mathcal{M}, \delta(s, a_C, a_{\Ag \setminus C}) \models A.
\end{aligned}
\end{equation}
In particular, $\Pos{\varnothing}A$ and $\Neg{\Ag}A$ both assert that $A$ holds
at \emph{every} joint-action successor of $s$, whereas $\Pos{\Ag}A$ and
$\Neg{\varnothing}A$ assert that $A$ holds at \emph{some} joint-action successor.
For proper nonempty coalitions $\varnothing \subsetneq C \subsetneq \Ag$,
$\Neg{C}A$ lets $\Ag \setminus C$ respond \emph{after} observing $C$'s move
$a_C$, and is therefore strictly weaker than $\Pos{\Ag \setminus C}A$.

\subsection{State tests, derivatives, and strategy pasting}
\label{subsec:derivatives}

Consider a strategic source occurrence $o = (C, \psi)$, where $\psi$ is in path
negation normal form. Outside any nested strategic scopes $\coal{D}\theta$
occurring within $\psi$, $\psi$ is built from $\top, \bot$, signed state-test
literals, and the positive operators $\land, \lor, X, U, R$. Let $B_o$ be the finite set of tests needed at this level: proposition
names and the unsigned nested strategic occurrences reached before crossing
another strategic quantifier. A nested test refers to its occurrence in the
input. Both signs of a test use the same member of $B_o$. The alphabet remains
fixed for every residual of $o$. Within a source, we share structurally
identical temporal subformulas over these tests in a directed acyclic graph (DAG).

Each truth type $t \subseteq B_o$ determines a state-formula guard
\begin{equation}\label{eq:type-guard}
  \chi_t := \bigwedge_{\alpha \in t} \alpha
            \;\land\;
            \bigwedge_{\alpha \in B_o \setminus t} \NNF(\neg\alpha).
\end{equation}
We enumerate every subset of $B_o$. If a type
$t \subseteq B_o$ happens to be semantically unrealizable, its guard $\chi_t$
is simply unsatisfiable and will be closed by subsequent proof steps, requiring
no semantic satisfiability filter during unfolding.

For any path formula $\theta$ in NNF over the signed state literals of $B_o$
(writing $\alpha$ and $\overline{\alpha}$ for a test $\alpha \in B_o$ and its
formal negation) and any type $t \subseteq B_o$, define the one-step
\emph{word derivative} $\partial_t\theta$ inductively by
\begin{equation}\label{eq:derivative}
\begin{aligned}
  \partial_t\top &= \top, &
  \partial_t\bot &= \bot,\\
  \partial_t\alpha &=
    \begin{cases}
      \top, & \alpha \in t,\\
      \bot, & \alpha \notin t,
    \end{cases} &
  \partial_t\overline{\alpha} &=
    \begin{cases}
      \top, & \alpha \notin t,\\
      \bot, & \alpha \in t,
    \end{cases}\\
  \partial_t(\theta \land \eta) &= \partial_t\theta \land \partial_t\eta, &
  \partial_t(\theta \lor \eta)  &= \partial_t\theta \lor \partial_t\eta,\\
  \partial_t(X\theta) &= \theta,\\
  \partial_t(\theta U \eta) &= \partial_t\eta \lor \bigl(\partial_t\theta \land (\theta U \eta)\bigr),\\
  \partial_t(\theta R \eta) &= \partial_t\eta \land \bigl(\partial_t\theta \lor (\theta R \eta)\bigr).
\end{aligned}
\end{equation}
For finite words $u \in (2^{B_o})^*$, extend $\partial_u$ iteratively by
$\partial_\varepsilon\theta := \theta$ and
$\partial_{ut}\theta := \partial_t(\partial_u\theta)$. Throughout, residuals are
normalized only modulo propositional equivalence over the fixed basis of source
state literals and temporal-rooted source subformulas. Distinct temporal subformulas remain distinct atoms of the quotient.

\begin{lemma}[Word derivative adequacy]\label{lem:derivative}
For every path formula $\theta$ in NNF over $B_o$, every letter $t \in 2^{B_o}$,
and every infinite type word $w \in (2^{B_o})^\omega$,
\[
  tw \models \theta
  \quad\Longleftrightarrow\quad
  w \models \partial_t\theta.
\]
Consequently, $uw \models \theta$ if and only if $w \models \partial_u\theta$
for every finite prefix $u \in (2^{B_o})^*$.
\end{lemma}

\begin{proof}
We proceed by structural induction on $\theta$. The cases of $\top$, $\bot$,
signed literals $\alpha$ and $\overline{\alpha}$, $\land$, $\lor$, and $X$ are
immediate from their semantic definitions. For $\theta_1 U \theta_2$,
$tw \models \theta_1 U \theta_2$ holds if and only if either $tw \models \theta_2$
(witnessed at position $0$) or both $tw \models \theta_1$ and
$w \models \theta_1 U \theta_2$ (witnessed at some position $k \ge 1$). Applying
the induction hypothesis to $\theta_1$ and $\theta_2$ yields
$w \models \partial_t\theta_2 \lor (\partial_t\theta_1 \land (\theta_1 U \theta_2))$.
The case $\theta_1 R \theta_2$ follows dually from
$tw \models \theta_1 R \theta_2 \iff tw \models \theta_2 \land (tw \models \theta_1 \lor w \models \theta_1 R \theta_2)$.
Induction on $|u|$ gives the finite-prefix extension.
\end{proof}

\begin{lemma}[Strategy restriction and pasting]\label{lem:pasting}
For every coalition $C \subseteq \Ag$ and path formula $\theta$,
\begin{equation}\label{eq:next-factoring}
  \coal{C}X\theta \;\equiv\; \Pos{C}\coal{C}\theta.
\end{equation}
Consequently, for every strategic source $o = (C, \psi)$ with frozen state-test
alphabet $B_o$,
\begin{align}
  \coal{C}\psi
  &\;\equiv\;
  \bigvee_{t \subseteq B_o}
  \bigl(\chi_t \land \Pos{C}\coal{C}\partial_t\psi\bigr),
  \label{eq:strategyplus}\\
  \neg\coal{C}\psi
  &\;\equiv\;
  \bigvee_{t \subseteq B_o}
  \bigl(\chi_t \land \Neg{C}(\neg\coal{C}\partial_t\psi)\bigr).
  \label{eq:strategyminus}
\end{align}
\end{lemma}

\begin{proof}
To verify \eqref{eq:next-factoring} at a state $s$ of a CGS $\mathcal{M}$,
suppose first that $f_C$ witnesses $\mathcal{M}, s \models \coal{C}X\theta$. Let
$a_C := (f_a(s))_{a \in C} \in \Act_C(s)$ be the initial move prescribed by
$f_C$. For any opposing move $a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s)$
with successor $s' = \delta(s, a_C, a_{\Ag \setminus C})$, define the shifted
strategy $f_C^{(s')}$ on histories $s' s_2 \cdots s_k$ starting at $s'$ by
$f_a^{(s')}(s' s_2 \cdots s_k) := f_a(s s' s_2 \cdots s_k)$. Every path
$\pi' \in \Out(s', f_C^{(s')})$ prepends to $s\pi' \in \Out(s, f_C)$, which
satisfies $X\theta$, so $\mathcal{M}, \pi' \models \theta$. Hence
$\mathcal{M}, s' \models \coal{C}\theta$ for every opposing response, proving
$\mathcal{M}, s \models \Pos{C}\coal{C}\theta$.

Conversely, suppose $\mathcal{M}, s \models \Pos{C}\coal{C}\theta$, witnessed
by an initial move $a_C \in \Act_C(s)$ such that every successor
$s' \in \{\delta(s, a_C, a_{\Ag \setminus C}) : a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s)\}$
admits a winning strategy $g_C^{(s')}$ for $\theta$. Define a single pasted
strategy $f_C$ by setting $f_a(s) := (a_C)_a$ on the singleton history $s$,
$f_a(s s' s_2 \cdots s_k) := g_a^{(s')}(s' s_2 \cdots s_k)$ whenever $s'$ is in
the above successor set, and choosing any available action on unreached
histories (well-defined because every $\Act_a$ is nonempty). Every outcome
$\pi \in \Out(s, f_C)$ has $\pi_1 = s'$ for some opposing initial move and
$\pi_{\ge 1} \in \Out(s', g_C^{(s')})$, so $\mathcal{M}, \pi_{\ge 1} \models \theta$
and thus $\mathcal{M}, s \models \coal{C}X\theta$.

For \eqref{eq:strategyplus}, at any state $s$ exactly one guard $\chi_t$ holds,
namely for $t = \{\alpha \in B_o : \mathcal{M}, s \models \alpha\}$. On every
path $\pi$ starting at $s$, the induced state-test sequence begins with $t$, so
Lemma~\ref{lem:derivative} gives $\mathcal{M}, \pi \models \psi \iff
\mathcal{M}, \pi_{\ge 1} \models \partial_t\psi \iff \mathcal{M}, \pi \models X\partial_t\psi$.
Therefore $\mathcal{M}, s \models \coal{C}\psi \iff \mathcal{M}, s \models \coal{C}X\partial_t\psi$,
which matches \eqref{eq:strategyplus} by \eqref{eq:next-factoring}. Finally,
negating \eqref{eq:strategyplus} and exploiting the mutual exclusivity and
exhaustiveness of $\{\chi_t : t \subseteq B_o\}$ distributes negation directly
onto $\Pos{C}\coal{C}\partial_t\psi$, yielding \eqref{eq:strategyminus} via
$\neg\Pos{C}A = \Neg{C}\neg A$.
\end{proof}

\begin{remark}[Preservation of strategic scope]\label{rem:no-distribution}
Equations \eqref{eq:strategyplus} and \eqref{eq:strategyminus} keep the
entire derivative under one occurrence of $\coal{C}$. This matters even for a
disjunctive residual, since the disjunct satisfied may depend on the outcome.
\end{remark}

\section{One-step coalition rules and action tables}\label{sec:onestep}

A refutation judgment $\Refute(\Gamma)$ asserts joint unsatisfiability of the
finite set $\Gamma$. In backward proof search a conjunction adds both operands to
one premise, a disjunction gives two premises, and a branch closes on $\bot$
or complementary literals.

We use the one-step coalition rules of C\^{i}rstea, Kupke, and Pattinson
\cite[Example~4.5(4) and Proposition~4.8]{CKP11}. We give the action-table
argument because the model construction in Section~\ref{sec:cyclic} needs to
assign a successor to each selected rule instance.
\begin{equation*}\label{eq:C1}
  \frac{\Refute(A_1, \ldots, A_k)}
       {\Refute\bigl(\Gamma,\, \Pos{C_1}A_1, \ldots, \Pos{C_k}A_k\bigr)}
  \qquad \bigl(C_i \cap C_j = \varnothing \text{ for all } 1 \le i < j \le k\bigr),
  \tag{C1}
\end{equation*}
\begin{equation*}\label{eq:C2}
  \frac{\Refute(A_1, \ldots, A_k,\, B,\, E_1, \ldots, E_m)}
       {\Refute\bigl(\Gamma,\, \Pos{C_1}A_1, \ldots, \Pos{C_k}A_k,\,
                     \Neg{D}B,\, \Neg{\Ag}E_1, \ldots, \Neg{\Ag}E_m\bigr)}
  \qquad
  \begin{matrix}
    C_i \cap C_j = \varnothing \; (i \neq j),\\[1pt]
    C_i \subseteq D \; (1 \le i \le k).
  \end{matrix}
  \tag{C2}
\end{equation*}
The rules allow all list lengths $k,m\ge0$. Three boundary cases will be used below.
\begin{itemize}
\item Taking $k = 0$ in \eqref{eq:C1} yields the empty target premise
  $\Refute(\varnothing)$. The empty set is jointly satisfiable, so
  $\Refute(\varnothing)$ is a losing position for the refuter. Including the $k=0$ instance
  simply ensures that every modal state has at least one applicable rule.
\item In \eqref{eq:C2}, the distinguished dual coalition $D \subseteq \Ag$ is
  allowed to equal the grand coalition $\Ag$ (in which case $\Neg{\Ag}B$ plays
  the role of the distinguished obligation alongside any remaining universal
  duals $\Neg{\Ag}E_1, \ldots, \Neg{\Ag}E_m$).
\item Multiple distinct obligations with $C_i = \varnothing$ satisfy
  $\varnothing \cap \varnothing = \varnothing$ and $\varnothing \subseteq D$,
  and may therefore all be selected simultaneously in a single application of
  \eqref{eq:C1} or \eqref{eq:C2}.
\end{itemize}

\begin{lemma}[One-step soundness and canonical action-table realization]
\label{lem:onestep}
Rules \eqref{eq:C1} and \eqref{eq:C2} are sound refutation rules over all
concurrent game structures. Conversely, let $\mathcal{O}$ be any finite
collection of positive obligations $\Pos{C_i}A_i$ ($0 \le i < n$), proper dual
obligations $\Neg{D_j}B_j$ ($0 \le j < \ell$, with $D_j \subsetneq \Ag$), and
universal dual obligations $\Neg{\Ag}E_h$ ($0 \le h < m$). Suppose that for
every applicable rule instance $\iota$ of \eqref{eq:C1} or \eqref{eq:C2} drawn
from $\mathcal{O}$, its target set $T_\iota$ is assigned a designated realizing
point $x_\iota$. Then there exists a finite action table over $\Ag$ whose every
joint-action row $\sigma$ maps to $x_{\iota_\sigma}$ for a specific applicable
rule instance $\iota_\sigma$, and which satisfies every obligation in
$\mathcal{O}$ whenever each $x_\iota$ satisfies all formulas in $T_\iota$.
\end{lemma}

\begin{proof}
\emph{Soundness.}
Suppose a state $s$ of a CGS $\mathcal{M}$ satisfies every formula in the conclusion sequent of
\eqref{eq:C1}. For each $1 \le i \le k$, select a move $a_{C_i} \in \Act_{C_i}(s)$
witnessing $\Pos{C_i}A_i$. Because $C_1, \ldots, C_k$ are pairwise disjoint,
these moves combine without conflict on $C := \bigcup_{i=1}^k C_i$ and extend
(by nonemptiness of action sets) to a full joint action $\sigma$ at $s$, whose
successor $\delta(s, \sigma)$ satisfies $A_1, \ldots, A_k$. Hence if
$\{A_1, \ldots, A_k\}$ is unsatisfiable, so is the conclusion.

Suppose next that $s$ satisfies every formula in the conclusion sequent of \eqref{eq:C2}. Since
$C_1, \ldots, C_k$ are pairwise disjoint subsets of $D$, combine their
witnessing moves $a_{C_i}$ on $\bigcup_{i=1}^k C_i \subseteq D$ and extend
arbitrarily to a $D$-move $a_D \in \Act_D(s)$. By $\mathcal{M}, s \models \Neg{D}B$,
choose a complementary response $a_{\Ag \setminus D} \in \Act_{\Ag \setminus D}(s)$
such that $s' = \delta(s, a_D, a_{\Ag \setminus D}) \models B$. Because $a_D$
extends $a_{C_i}$ for every $i$, $s'$ also satisfies $A_1, \ldots, A_k$. Since $\Neg{\Ag}E_h$ holds across all joint moves, $s'$ satisfies
$E_1, \ldots, E_m$ as well. Soundness of \eqref{eq:C2} follows.

\smallskip
\emph{Canonical action-table construction.}
Assign to every agent $a \in \Ag$ the common finite action set
\[
  \Act_a :=
  \begin{cases}
    \{0, 1, \ldots, n + \ell - 1\}, & \text{if } n + \ell > 0,\\
    \{0\},                          & \text{if } n + \ell = 0.
  \end{cases}
\]
Think of $\{0, \ldots, n-1\}$ as \emph{positive coordination indices} and
$\{n, \ldots, n+\ell-1\}$ as \emph{negative modular votes}. Given any joint
action $\sigma = (\sigma_a)_{a \in \Ag} \in \prod_{a \in \Ag}\Act_a$:
\begin{enumerate}[label=\arabic*.]
\item \emph{Active positive obligations.}
  Declare positive index $i \in \{0, \ldots, n-1\}$ \emph{active} under $\sigma$
  if $\sigma_a = i$ for every $a \in C_i$, and write $I(\sigma)$ for the set of
  all active positive indices. Empty coalitions ($C_i = \varnothing$) are
  vacuously active in every row. For any two distinct $i, i' \in I(\sigma)$, we
  must have $C_i \cap C_{i'} = \varnothing$, since no agent $a$ can
  simultaneously satisfy $\sigma_a = i$ and $\sigma_a = i'$.
\item \emph{Active proper dual obligation.}
  If $\ell > 0$, define the set of negative voters and their modular sum by
  \[
    N(\sigma) := \{a \in \Ag : \sigma_a \ge n\},
    \qquad
    j(\sigma) := \sum_{a \in N(\sigma)} (\sigma_a - n) \bmod \ell
    \;\in\; \{0, \ldots, \ell - 1\},
  \]
  and declare the unique candidate $j(\sigma)$ \emph{active} if and only if
  $\Ag \setminus D_{j(\sigma)} \subseteq N(\sigma)$. (When $\ell = 0$, no proper
  dual obligation is active.) Whenever $j = j(\sigma)$ is active,
  every active positive index $i \in I(\sigma)$ automatically satisfies
  $C_i\subseteq D_j$. Indeed, every agent outside $D_j$ plays a vote
  $\sigma_a\ge n>i$ and therefore lies outside $C_i$.
\item \emph{Row rule instance and outcome.}
  The active obligations determine $\iota_\sigma$ by the following cases.
  \begin{itemize}
  \item If a proper dual index $j = j(\sigma)$ is active, let $\iota_\sigma$ be
    the instance of \eqref{eq:C2} selecting $\{\Pos{C_i}A_i : i \in I(\sigma)\}$,
    the distinguished dual $\Neg{D_j}B_j$, and all universal duals
    $\Neg{\Ag}E_0, \ldots, \Neg{\Ag}E_{m-1}$.
  \item If no proper dual is active and $m > 0$, let $\iota_\sigma$ be the
    instance of \eqref{eq:C2} selecting $\{\Pos{C_i}A_i : i \in I(\sigma)\}$,
    distinguished universal dual $\Neg{\Ag}E_0$ (with $D = \Ag$), and remaining
    universal duals $\Neg{\Ag}E_1, \ldots, \Neg{\Ag}E_{m-1}$.
  \item If no proper dual is active and $m = 0$, let $\iota_\sigma$ be the
    instance of \eqref{eq:C1} selecting $\{\Pos{C_i}A_i : i \in I(\sigma)\}$
    (which reduces to the $k=0$ empty-target instance when $I(\sigma)=\varnothing$).
  \end{itemize}
  Define the transition outcome of row $\sigma$ to be $x_{\iota_\sigma}$.
\end{enumerate}

It remains to verify the obligations in $\mathcal{O}$.
\begin{itemize}
\item For $\Pos{C_i}A_i$ ($0 \le i < n$, so $n + \ell > 0$): let every agent
  $a \in C_i$ play $\sigma_a = i$. Under \emph{any} complementary action of
  $\Ag \setminus C_i$, index $i$ belongs to $I(\sigma)$ (vacuously so when
  $C_i = \varnothing$), so $A_i \in T_{\iota_\sigma}$ holds at
  $x_{\iota_\sigma}$.
\item For $\Neg{D_j}B_j$ ($0 \le j < \ell$, so $n + \ell > 0$ and
  $\Ag \setminus D_j \neq \varnothing$): let $a_{D_j}$ be any move chosen by
  $D_j$. Partition $D_j$ into $D_j^+ := \{a \in D_j : \sigma_a < n\}$ and
  $D_j^- := \{a \in D_j : \sigma_a \ge n\}$. Choose a distinguished agent
  $a^* \in \Ag \setminus D_j$, let every other agent
  $a \in (\Ag \setminus D_j) \setminus \{a^*\}$ play $\sigma_a = n$ (contributing
  $0$ to the modular sum), and let $a^*$ play $\sigma_{a^*} = n + r$ where
  $r \in \{0, \ldots, \ell-1\}$ is the unique residue satisfying
  \[
    r + \sum_{a \in D_j^-} (\sigma_a - n) \;\equiv\; j \pmod{\ell}.
  \]
  For the resulting joint action $\sigma$, we have
  $\Ag \setminus D_j \subseteq N(\sigma)$ and $j(\sigma) = j$, so $\Neg{D_j}B_j$
  is activated and $B_j \in T_{\iota_\sigma}$ holds at $x_{\iota_\sigma}$.
\item For $\Neg{\Ag}E_h$ ($0 \le h < m$): by Step~3, every row instance
  $\iota_\sigma$ includes all universal duals, so $E_h \in T_{\iota_\sigma}$
  holds across all rows (including the singleton dummy table when $n = \ell = 0$).
\end{itemize}
This completes the proof in all cases.
\end{proof}

\begin{remark}[Instance-indexed targets]\label{rem:parametric-table}
Two rule instances with the same target formulas may be assigned different
points $x_\iota$. Each row retains its own index $\iota_\sigma$. In the model
of Section~\ref{subsec:cyclic-completeness}, the points also record the memory
of the proof-search strategy.
\end{remark}

\section{A formula ledger for path objectives}
\label{sec:ledger}

The logical Master Theorem for linear temporal logic describes the language
of a path formula by safety and recurrence conditions \cite{EKS18,EKS20}.
We use the deterministic monitors of \cite[Section~6]{EKS18} to annotate
strategic residuals. A monitor that succeeds or fails on the current letter
can restart at the next position. Each reset produces an event. The resulting event stream determines whether the path
satisfies the parity condition.

\subsection{Source formulas and their projections}
\label{subsec:ledger-projections}

Fix a path objective $\psi$ in negation normal form over a finite alphabet
$\Sigma$ of opaque state tests. (When applied to an $\ATL$ strategic source
$o = (C, \psi)$ in Section~\ref{sec:cyclic}, we take $\Sigma = B_o$.) A letter
$t \in 2^\Sigma$ assigns truth values to the tests in $\Sigma$ at a single path
position, with no semantic dependencies assumed among distinct members of
$\Sigma$. The primitive temporal operators of $\psi$ are $X$, $U$, and $R$. We expand $F(-)$ and $G(-)$ in $\psi$ as
$\top U (-)$ and $\bot R (-)$ before collecting subformulas. Fix a syntax DAG
for $\psi$ sharing structurally identical subformulas, and denote by
$\mu(\psi)$ and $\nu(\psi)$ the finite sets of $U$-rooted and $R$-rooted source
subformula nodes of $\psi$, respectively. All subsequent derivatives preserve
the node identities of this frozen source DAG.

For an infinite word $w = t_0 t_1 t_2 \cdots \in (2^\Sigma)^\omega$, write
$w_{<i} := t_0 \cdots t_{i-1}$, $w[j:i) := t_j \cdots t_{i-1}$, and
$w_{\ge i} := t_i t_{i+1} \cdots$, and define the ordinary residual stream by
\[
  r_0 := \psi,
  \qquad
  r_{i+1} := \partial_{t_i} r_i = \partial_{w_{<i+1}}\psi,
\]
using the derivative rules \eqref{eq:derivative}. By Lemma~\ref{lem:derivative},
\begin{equation}\label{eq:ledger-derivative-semantics}
  uw \models \psi
  \quad\Longleftrightarrow\quad
  w \models \partial_u\psi
  \qquad\bigl(\forall u \in (2^\Sigma)^*,\; w \in (2^\Sigma)^\omega\bigr).
\end{equation}

\begin{definition}[Safety and co-safety projections]\label{def:projections}
For $M \subseteq \mu(\psi)$, define the \emph{safety projection} $V_M$ on source
subformulas and their positive Boolean combinations by preserving $\top, \bot$,
signed state literals, $\land, \lor, X, R$, and using the following clause at each $U$-node.
\[
  V_M(\alpha U \beta) :=
  \begin{cases}
    (V_M\alpha) \Wop (V_M\beta), & \alpha U \beta \in M,\\
    \bot,                        & \alpha U \beta \notin M.
  \end{cases}
\]
Dually, for $N \subseteq \nu(\psi)$, define the \emph{co-safety projection}
$T_N$ by preserving $\top, \bot$, signed state literals, $\land, \lor, X, U$,
and using the following clause at each $R$-node.
\[
  T_N(\alpha R \beta) :=
  \begin{cases}
    \top,                        & \alpha R \beta \in N,\\
    (T_N\alpha) \Mop (T_N\beta), & \alpha R \beta \notin N.
  \end{cases}
\]
Here weak until $\Wop$ and strong release $\Mop$ are internal temporal
abbreviations defined by
\begin{equation}\label{eq:weak-strong-abbreviations}
  \alpha \Wop \beta := \beta R (\alpha \lor \beta),
  \qquad
  \alpha \Mop \beta := \beta U (\alpha \land \beta).
\end{equation}
Membership in $M$ or $N$ is tested exclusively at original source DAG nodes,
never at the auxiliary $R$- or $U$-nodes introduced upon expanding $\Wop$ or
$\Mop$.
\end{definition}

After expanding $\Wop$ and $\Mop$ via \eqref{eq:weak-strong-abbreviations},
every formula $V_M\theta$ uses only $X$ and $R$ (hence is a \emph{safety}
formula), while every formula $T_N\theta$ uses only $X$ and $U$ (hence is a
\emph{co-safe} formula). In the notation of Esparza, K\v{r}et\'insk\'y, and
Sickert, $V_M$ and $T_N$ are precisely the operations $(-)[M]_\nu$ and
$(-)[N]_\mu$. Specializing their logical Master Theorem
\cite[Theorem~5.12]{EKS18} (see also \cite{EKS20}) to the $\{X, U, R\}$ source
syntax gives
\begin{equation}\label{eq:ledger-master}
\begin{split}
  w \models \psi
  \quad\Longleftrightarrow\quad
  \exists M \subseteq \mu(\psi)\;\exists N \subseteq \nu(\psi):\quad
  &\bigl(\exists i \ge 0:\; w_{\ge i} \models V_M r_i\bigr)\\
  &\land \bigwedge_{u \in M} w \models GF(T_N u)\\
  &\land \bigwedge_{v \in N} w \models FG(V_M v).
\end{split}
\end{equation}
The witness pair $(M, N)$ in \eqref{eq:ledger-master} depends on the
individual word $w$. Section~\ref{subsec:ex-disjunction} gives two outcomes of one strategy that require different witnesses.

\begin{definition}[Finite positive Boolean quotient]\label{def:boolean-quotient}
Given any fixed finite basis $B$ of formula atoms, let $\mathcal{P}(B)$ denote
the finite lattice of positive Boolean expressions generated from
$B \cup \{\bot, \top\}$ by $\land$ and $\lor$, quotiented by classical
propositional equivalence with the elements of $B$ treated as pairwise
independent propositional variables. Both signed literals $\alpha$ and
$\overline{\alpha}$ ($\alpha \in \Sigma$) may appear as distinct formal atoms in
$B$---avoiding any need to adjoin complementation identities to the quotient
lattice---while $\partial_t$ evaluates them consistently against $t \in 2^\Sigma$
via \eqref{eq:derivative}.

For ordinary residuals $r_i$, we take the source basis consisting of all signed
state literals and temporal-rooted subformulas of $\psi$. Derivatives and
projections are defined on positive formula representatives and descend to the
appropriate finite quotient $\mathcal{P}(B)$ because simultaneous substitution
into independent variables preserves propositional equivalence. Throughout this
section, $\xi \equiv_{\prop} \top$, $\xi \equiv_{\prop} \bot$, and
$\xi \Longrightarrow_{\prop} \zeta$ denote equality and implication in the
relevant finite propositional quotient $\mathcal{P}(B)$.
\end{definition}

Because source node identities govern membership tests in $M$ and $N$, distinct
temporal nodes of the source DAG are never merged via $\LTL$ semantic
equivalence prior to projection. To display an element of $\mathcal P(B)$ one
may use its irredundant monotone disjunctive normal form, ordering atoms and
conjunctions by a fixed order. In particular the graph identifies derivatives
by their Boolean classes even when successive calculations give different
expressions for the same class.
\begin{lemma}[Finite-prefix detection]\label{lem:ledger-prefix}
Let $w \in (2^\Sigma)^\omega$ be an infinite word.
\begin{enumerate}[label=(\alph*)]
\item If $\eta$ is a co-safe formula (built positively from $\top, \bot$, signed
  state literals, $\land, \lor, X, U$), then
  \[
    w \models \eta
    \quad\Longleftrightarrow\quad
    \exists k \ge 0:\; \partial_{w_{<k}}\eta \equiv_{\prop} \top
    \quad\Longleftrightarrow\quad
    \exists k \ge 1:\; \partial_{w_{<k}}\eta \equiv_{\prop} \top.
  \]
\item If $\zeta$ is a safety formula (built positively from $\top, \bot$, signed
  state literals, $\land, \lor, X, R$), then
  \[
    w \models \zeta
    \quad\Longleftrightarrow\quad
    \forall k \ge 0:\; \partial_{w_{<k}}\zeta \not\equiv_{\prop} \bot
    \quad\Longleftrightarrow\quad
    \forall k \ge 1:\; \partial_{w_{<k}}\zeta \not\equiv_{\prop} \bot.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\partial_t\top = \top$ and $\partial_t\bot = \bot$, the equivalence
between $k \ge 0$ and $k \ge 1$ in both parts is immediate: if
$\partial_{w_{<0}}\eta \equiv_{\prop} \top$, then
$\partial_{w_{<1}}\eta \equiv_{\prop} \top$; and if
$\partial_{w_{<0}}\zeta \equiv_{\prop} \bot$, then
$\partial_{w_{<1}}\zeta \equiv_{\prop} \bot$.

For (a), if $\partial_{w_{<k}}\eta \equiv_{\prop} \top$ for some $k \ge 0$, then
$w_{\ge k} \models \partial_{w_{<k}}\eta$ trivially, so $w \models \eta$ by
Lemma~\ref{lem:derivative}. Conversely, we prove by structural induction on
co-safe $\eta$ that $w \models \eta$ implies $\partial_{w_{<k}}\eta \equiv_{\prop} \top$
for some $k \ge 1$ (and hence for all $K \ge k$, by stability of $\top$). For
$\eta = \top$, $k=1$ works; $\eta = \bot$ is vacuous; for a signed state literal
$\ell$, $w \models \ell$ means $t_0 \models \ell$, so $\partial_{w_{<1}}\ell = \top$.
For $\eta_1 \lor \eta_2$, inherit the witness $k \ge 1$ of the satisfied
disjunct; for $\eta_1 \land \eta_2$, take $\max(k_1, k_2) \ge 1$; for
$X\eta_1$, if $w_{\ge 1} \models \eta_1$ is witnessed at $k_1 \ge 1$, then
$\partial_{w_{<1+k_1}}(X\eta_1) = \partial_{w[1:1+k_1)}\eta_1 \equiv_{\prop} \top$.
Finally, suppose $w \models \alpha U \beta$. Choose $m \ge 0$ such that
$w_{\ge m} \models \beta$ and $w_{\ge i} \models \alpha$ for all $0 \le i < m$.
By the induction hypothesis, there exist $k_\beta \ge 1$ with
$\partial_{w[m:m+k_\beta)}\beta \equiv_{\prop} \top$ and, for each $0 \le i < m$,
$k_i \ge 1$ with $\partial_{w[i:i+k_i)}\alpha \equiv_{\prop} \top$. Set
\[
  K := \max\bigl(\{m + k_\beta\} \cup \{i + k_i : 0 \le i < m\}\bigr) \;\ge\; m + 1 \;\ge\; 1.
\]
Unfolding $\partial_t(\alpha U \beta) = \partial_t\beta \lor (\partial_t\alpha \land (\alpha U \beta))$
across the first $m + 1$ letters $t_0, \ldots, t_m$ and continuing through
$t_{K-1}$ exhibits
\[
  \Bigl(\bigwedge_{i=0}^{m-1} \partial_{w[i:K)}\alpha\Bigr) \;\land\; \partial_{w[m:K)}\beta
\]
as a propositional disjunct of $\partial_{w_{<K}}(\alpha U \beta)$. Since
$K - i \ge k_i$ for each $i < m$ and $K - m \ge k_\beta$, every conjunct in this
disjunct is $\equiv_{\prop} \top$, whence
$\partial_{w_{<K}}(\alpha U \beta) \equiv_{\prop} \top$.

Part~(b) follows by De~Morgan duality on positive Boolean representatives:
pushing formal negation through $\zeta$ converts it into a co-safe formula
$\overline{\zeta}$ satisfying $\overline{\partial_t\zeta} = \partial_t\overline{\zeta}$
and $\partial_{w_{<k}}\zeta \equiv_{\prop} \bot \iff
\partial_{w_{<k}}\overline{\zeta} \equiv_{\prop} \top$. Since this formal
duality only evaluates signed literals at letters of $w$ and applies Boolean
De~Morgan laws without merging complementary formal atoms at $k=0$, it holds
directly in the independent signed-literal quotient of
Definition~\ref{def:boolean-quotient}.
\end{proof}

\begin{lemma}[Syntactic persistence of safety projections]
\label{lem:ledger-persistence}
For every $M \subseteq \mu(\psi)$, every letter $t \in 2^\Sigma$, and every
reachable ordinary residual $r = \partial_u\psi$,
\begin{equation}\label{eq:ledger-persistence}
  \partial_t(V_M r) \;\Longrightarrow_{\prop}\; V_M(\partial_t r).
\end{equation}
Consequently, for every infinite word $w \in (2^\Sigma)^\omega$, if
$w_{\ge i} \models V_M r_i$, then $w_{\ge j} \models V_M r_j$ for all $j \ge i$.
\end{lemma}

\begin{proof}
We first verify \eqref{eq:ledger-persistence} on every subformula $\theta$ of
the source DAG by structural induction. On constants and signed state literals,
both sides are identical. For $\theta = X\alpha$, both sides equal $V_M\alpha$.
Conjunction and disjunction preserve $\Longrightarrow_{\prop}$ by monotonicity.
For a source until node $u = \alpha U \beta \notin M$, $V_M u = \bot$, so the
left-hand side is $\partial_t\bot = \bot$ and \eqref{eq:ledger-persistence}
holds trivially. If $u = \alpha U \beta \in M$, then $V_M u = (V_M\alpha) \Wop (V_M\beta)$;
expanding $\Wop$ via \eqref{eq:weak-strong-abbreviations} and applying
propositional distributivity gives
\[
  \partial_t(V_M u)
  \;\equiv_{\prop}\;
  \partial_t(V_M\beta) \lor \bigl(\partial_t(V_M\alpha) \land V_M u\bigr),
  \qquad
  V_M(\partial_t u)
  \;=\;
  V_M(\partial_t\beta) \lor \bigl(V_M(\partial_t\alpha) \land V_M u\bigr),
\]
so the induction hypotheses on $\alpha$ and $\beta$ yield
\eqref{eq:ledger-persistence}. For a source release node $v = \alpha R \beta$,
\[
  \partial_t(V_M v)
  \;=\;
  \partial_t(V_M\beta) \land \bigl(\partial_t(V_M\alpha) \lor V_M v\bigr),
  \qquad
  V_M(\partial_t v)
  \;=\;
  V_M(\partial_t\beta) \land \bigl(V_M(\partial_t\alpha) \lor V_M v\bigr),
\]
and the induction hypotheses again apply. Since every reachable residual $r$ is
a positive Boolean combination of source basis atoms, monotonicity of positive
Boolean substitution extends \eqref{eq:ledger-persistence} to $r$ independently
of the chosen quotient representative.

Semantically, Lemma~\ref{lem:derivative} and \eqref{eq:ledger-persistence} yield
\[
  w_{\ge i} \models V_M r_i
  \;\Longrightarrow\;
  w_{\ge i+1} \models \partial_{t_i}(V_M r_i)
  \;\Longrightarrow\;
  w_{\ge i+1} \models V_M(\partial_{t_i} r_i) = V_M r_{i+1},
\]
and induction gives $w_{\ge j} \models V_M r_j$ for all $j \ge i$. (Note that
\eqref{eq:ledger-persistence} is in general a strict implication rather than an
equivalence: for $u = p U q \notin M$ and $t = \{q\}$, $\partial_t(V_M u) = \bot$
whereas $V_M(\partial_t u) = V_M(\top \lor (\bot \land u)) \equiv_{\prop} \top$.)
\end{proof}

\subsection{Reset registers and acceptance}
\label{subsec:ledger-registers}

\begin{definition}[Immediate-reset formula ledger]\label{def:formula-ledger}
Associated with a fixed source objective $\psi$ over $\Sigma$, the \emph{formula
ledger} maintains the ordinary residual $r$ alongside three finite families of
parallel formula registers:
\begin{align*}
  z_M     &\qquad \bigl(M \subseteq \mu(\psi)\bigr),
          &&\text{the changing safety trials;}\\
  a_{u,N} &\qquad \bigl(u \in \mu(\psi),\; N \subseteq \nu(\psi)\bigr),
          &&\text{the repeated co-safe searches;}\\
  c_{v,M} &\qquad \bigl(v \in \nu(\psi),\; M \subseteq \mu(\psi)\bigr),
          &&\text{the repeated safety trials.}
\end{align*}
Their initial configuration at the start of a word is
\begin{equation}\label{eq:ledger-initial}
  r = \psi,
  \qquad
  z_M = V_M\psi,
  \qquad
  a_{u,N} = F(T_N u),
  \qquad
  c_{v,M} = G(V_M v),
\end{equation}
where $F(\eta) := \top U \eta$ and $G(\zeta) := \bot R \zeta$. Introduce the
finite event alphabet
\[
  E := \{b_M : M \subseteq \mu(\psi)\}
       \;\cup\;
       \{g_{u,N} : u \in \mu(\psi),\; N \subseteq \nu(\psi)\}
       \;\cup\;
       \{f_{v,M} : v \in \nu(\psi),\; M \subseteq \mu(\psi)\}.
\]
Upon reading a letter $t \in 2^\Sigma$, the ledger first computes the next
ordinary residual $r' := \partial_t r$ and updates every register in parallel by
a single derivative step. A register resets as soon as its derivative reaches the
trigger specified below:
\begin{equation}\label{eq:ledger-update}
\begin{aligned}
  q = \partial_t z_M:\quad
  (z'_M, \text{event}) &:=
    \begin{cases}
      (V_M r',\, b_M), & \text{if } q \equiv_{\prop} \bot,\\
      (q,\, \text{none}), & \text{otherwise};
    \end{cases}\\[4pt]
  q = \partial_t a_{u,N}:\quad
  (a'_{u,N}, \text{event}) &:=
    \begin{cases}
      (F(T_N u),\, g_{u,N}), & \text{if } q \equiv_{\prop} \top,\\
      (q,\, \text{none}),    & \text{otherwise};
    \end{cases}\\[4pt]
  q = \partial_t c_{v,M}:\quad
  (c'_{v,M}, \text{event}) &:=
    \begin{cases}
      (G(V_M v),\, f_{v,M}), & \text{if } q \equiv_{\prop} \bot,\\
      (q,\, \text{none}),    & \text{otherwise}.
    \end{cases}
\end{aligned}
\end{equation}
The transition emits the subset $S \subseteq E$ of all events triggered across
\eqref{eq:ledger-update}. Each reset value starts its new monitoring phase at
the \emph{next} word position: the current letter $t$ is consumed once, and no
second derivative is applied to a reset formula during the same transition.
\end{definition}

\begin{table}[tbp]
\centering
\caption{The reset events and their meanings along an infinite word $w$.}
\label{tab:ledger-registers}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Register & Trigger & Next value at reset & Event condition \\
\midrule
$z_M$ & $q\equiv_\prop\bot$ & $V_M r'$ &
$\Fin(b_M)\iff\exists i\;w_{\ge i}\models V_M r_i$ \\
$a_{u,N}$ & $q\equiv_\prop\top$ & $F(T_Nu)$ &
$\Inf(g_{u,N})\iff w\models GF(T_Nu)$ \\
$c_{v,M}$ & $q\equiv_\prop\bot$ & $G(V_Mv)$ &
$\Fin(f_{v,M})\iff w\models FG(V_Mv)$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:ledger-registers} gives the meaning of the events. Along
an infinite run emitting $S_0 S_1 S_2 \cdots \in (2^E)^\omega$, write $\Inf(e)$
when $e \in S_i$ for infinitely many $i \ge 0$, and $\Fin(e)$ otherwise. The
\emph{ledger acceptance condition} is the explicit Boolean combination
\begin{equation}\label{eq:ledger-acceptance}
  \mathcal{A}_\psi :=
  \bigvee_{\substack{M \subseteq \mu(\psi)\\ N \subseteq \nu(\psi)}}
  \Biggl(
    \Fin(b_M)
    \;\land\;
    \bigwedge_{u \in M} \Inf(g_{u,N})
    \;\land\;
    \bigwedge_{v \in N} \Fin(f_{v,M})
  \Biggr).
\end{equation}
Because all registers evolve deterministically in parallel, no nondeterministic
branching over $(M, N)$ occurs during transitions; $\mathcal{A}_\psi$ is
evaluated on each resulting infinite event stream.

\begin{lemma}[Changing safety trial]\label{lem:ledger-z}
For every $M \subseteq \mu(\psi)$ and infinite word $w \in (2^\Sigma)^\omega$,
\[
  \Fin(b_M)
  \quad\Longleftrightarrow\quad
  \exists i \ge 0:\; w_{\ge i} \models V_M r_i.
\]
\end{lemma}

\begin{proof}
Each monitoring phase of $z_M$ begins either at position $j = 0$ or at position
$j \ge 1$ immediately following a transition that emitted $b_M$, initialized in
both cases to $V_M r_j$. Until the next emission of $b_M$, the register value at
position $j + k$ ($k \ge 0$) is $\partial_{w[j:j+k)}(V_M r_j)$.

Suppose $\Fin(b_M)$ holds, and let $j \ge 0$ be the starting position of the
final phase. Because $b_M$ is never emitted after $j$, we have
$\partial_{w[j:j+k)}(V_M r_j) \not\equiv_{\prop} \bot$ for every $k \ge 1$.
Since $V_M r_j$ is a safety formula, Lemma~\ref{lem:ledger-prefix}(b) yields
$w_{\ge j} \models V_M r_j$.

Conversely, suppose $w_{\ge i_0} \models V_M r_{i_0}$ for some $i_0 \ge 0$. By
Lemma~\ref{lem:ledger-persistence}, $w_{\ge j} \models V_M r_j$ holds for every
$j \ge i_0$. If $b_M$ were emitted infinitely often, some emission would reset
$z_M$ to $V_M r_j$ at a position $j \ge i_0$. By Lemma~\ref{lem:ledger-prefix}(b),
no derivative $\partial_{w[j:j+k)}(V_M r_j)$ ($k \ge 1$) of a true safety
formula can equal $\bot$, so this phase can never fail---contradicting the
occurrence of any subsequent $b_M$ event. Thus $\Fin(b_M)$ holds.
\end{proof}

\begin{lemma}[Repeated co-safe search]\label{lem:ledger-a}
For every $u \in \mu(\psi)$, $N \subseteq \nu(\psi)$, and
$w \in (2^\Sigma)^\omega$,
\[
  \Inf(g_{u,N})
  \quad\Longleftrightarrow\quad
  w \models GF(T_N u).
\]
\end{lemma}

\begin{proof}
Put $\eta := T_N u$, so $F\eta = \top U \eta$ is co-safe and initializes every
phase of $a_{u,N}$. If a phase starting at position $j$ terminates at $j + k$
($k \ge 1$) by emitting $g_{u,N}$, then $\partial_{w[j:j+k)}(F\eta) \equiv_{\prop} \top$,
whence $w_{\ge j} \models F\eta$ by Lemma~\ref{lem:ledger-prefix}(a). If
$\Inf(g_{u,N})$ holds, infinitely many phases terminate at strictly increasing
positions. Their starting positions $j$ are unbounded, so for every
$i \ge 0$ there exists $j \ge i$ with $w_{\ge j} \models F\eta$, which entails
$w \models GF\eta$.

Conversely, suppose $w \models GF\eta$ while $g_{u,N}$ is emitted only finitely
often, and let $j \ge 0$ start the final phase. Then $w_{\ge j} \models F\eta$.
Because $F\eta$ is co-safe, Lemma~\ref{lem:ledger-prefix}(a) guarantees some
$k \ge 1$ with $\partial_{w[j:j+k)}(F\eta) \equiv_{\prop} \top$, forcing the
final phase to emit $g_{u,N}$ at or before step $j + k$, a contradiction.
\end{proof}

\begin{lemma}[Repeated safety trial]\label{lem:ledger-c}
For every $v \in \nu(\psi)$, $M \subseteq \mu(\psi)$, and
$w \in (2^\Sigma)^\omega$,
\[
  \Fin(f_{v,M})
  \quad\Longleftrightarrow\quad
  w \models FG(V_M v).
\]
\end{lemma}

\begin{proof}
Put $\zeta := V_M v$, so $G\zeta = \bot R \zeta$ is a safety formula
initializing every phase of $c_{v,M}$. If $\Fin(f_{v,M})$ holds, let $j \ge 0$
start the final phase. Then $\partial_{w[j:j+k)}(G\zeta) \not\equiv_{\prop} \bot$
for every $k \ge 1$, so $w_{\ge j} \models G\zeta$ by
Lemma~\ref{lem:ledger-prefix}(b), proving $w \models FG\zeta$.

Conversely, suppose $w_{\ge n} \models G\zeta$ for some $n \ge 0$. Any phase
already in progress before $n$ can fail at most once at or after $n$. Any phase
initialized at a position $j \ge n$ starts with $G\zeta$ true on $w_{\ge j}$,
so by Lemma~\ref{lem:ledger-prefix}(b) none of its positive-length derivatives
can equal $\bot$, preventing all further emissions of $f_{v,M}$. Hence
$\Fin(f_{v,M})$ holds.
\end{proof}

\begin{theorem}[Exact ledger acceptance]\label{thm:ledger-correct}
For every infinite word $w \in (2^\Sigma)^\omega$, the deterministic ledger run
initialized by \eqref{eq:ledger-initial} satisfies the recurrent-event condition
$\mathcal{A}_\psi$ in \eqref{eq:ledger-acceptance} if and only if
$w \models \psi$.
\end{theorem}

\begin{proof}
For each fixed pair $(M, N) \in 2^{\mu(\psi)} \times 2^{\nu(\psi)}$,
Lemmas~\ref{lem:ledger-z}, \ref{lem:ledger-a}, and \ref{lem:ledger-c} identify
the corresponding disjunct of $\mathcal{A}_\psi$ with the three semantic
conjuncts on the right-hand side of the Master Theorem \eqref{eq:ledger-master}.
Taking the disjunction over all pairs $(M, N)$ yields the equivalence.
\end{proof}

\begin{proposition}[Finiteness and effectiveness of the ledger space]
\label{prop:ledger-finite}
For every fixed path objective $\psi$ over $\Sigma$, the formula ledger possesses
only finitely many propositionally normalized configurations, and all transition
updates and $\top/\bot$ reset tests are effective Boolean computations over
fixed finite atom bases.
\end{proposition}

\begin{proof}
Let $B_{\mathrm{src}}$ be the finite basis of signed state literals and
temporal-rooted subformulas of the source DAG of $\psi$. Every ordinary residual
$r'$ belongs to $\mathcal{P}(B_{\mathrm{src}})$. For each fixed
$M \subseteq \mu(\psi)$, collect all signed state literals and temporal-rooted
subformulas appearing in $V_M\theta$ (with $\Wop$ expanded via
\eqref{eq:weak-strong-abbreviations}) as $\theta$ ranges over $B_{\mathrm{src}}$.
Because $V_M$ acts homomorphically on positive Boolean combinations, every reset
value $V_M r'$ lies in the positive Boolean quotient over this single fixed
finite basis $B^{(z)}_M$, and taking derivatives $\partial_t$ leaves
$\mathcal{P}(B^{(z)}_M)$ invariant. Thus varying $r'$ across resets never spawns
new temporal atoms.

Similarly, each $a_{u,N}$ evolves entirely inside the fixed finite subformula
basis of $F(T_N u)$ (with $\Mop$ expanded), and each $c_{v,M}$ evolves inside
the fixed finite subformula basis of $G(V_M v)$. Since a finite basis $B$
supports at most $2^{2^{|B|}}$ Boolean functions---and hence finitely many
classes in $\mathcal{P}(B)$---and there are finitely many register coordinates,
the product configuration space is finite and all operations are computable via
canonical Boolean normalization.
\end{proof}

\begin{remark}[Projected syntax and proof-search complexity]
\label{rem:ledger-scope}
Proposition~\ref{prop:ledger-finite} guarantees effective finiteness of the
annotation space. Internal registers hold projected formulas built using $\Wop$
and $\Mop$, which need not be literal syntactic subformulas of $\psi$. Analyticity of the resulting proof system is therefore relative to these
explicitly bounded finite bases. Furthermore, finiteness of the ledger space
does not by itself establish an optimal worst-case complexity bound for cyclic
proof search, which is analyzed separately in Section~\ref{subsec:disc-size}.
\end{remark}

\subsection{From reset events to parity}
\label{subsec:ledger-lar}

We convert $\mathcal A_\psi$ to a parity condition by applying the
latest-appearance record \cite{GH82} to the individual events in $E$.
A clock symbol marks the end of every transition, including one on which
no event occurs.

\begin{definition}[Event latest-appearance record]\label{def:event-lar}
Let $E$ be the finite event alphabet of Definition~\ref{def:formula-ledger},
adjoin a fresh clock symbol $\# \notin E$, and put $E_{\#} := E \cup \{\#\}$ and
$m := |E_{\#}| = |E| + 1$. Fix a linear order on $E$. Whenever a ledger
transition emits an event subset $S \subseteq E$, serialize $S$ into the
nonempty finite block consisting of the elements of $S$ in increasing order
followed by $\#$. Each ledger step produces between $1$ and $m$ symbol
steps.

An \emph{event-order record} is a permutation $\pi = (e_1, \ldots, e_m)$ of
$E_{\#}$, listing symbols from most recently to least recently seen, starting
from a fixed initial permutation $\pi^0$. Define the accepting subset family
$\mathcal{F}_\psi \subseteq 2^{E_{\#}}$ by evaluating $\mathcal{A}_\psi$ in
\eqref{eq:ledger-acceptance} on $I \subseteq E_{\#}$: interpret $\Inf(e)$ as
$e \in I$, interpret $\Fin(e)$ as $e \notin I$, and ignore $\#$.

On reading a single block symbol $e$ currently located at $1$-based index $j$ in
$\pi = (e_1, \ldots, e_m)$ (so $e = e_j$), let $P := \{e_1, \ldots, e_j\}$, emit
the integer priority
\begin{equation}\label{eq:ledger-lar-priority}
  p :=
  \begin{cases}
    2j,     & \text{if } P \in \mathcal{F}_\psi,\\
    2j - 1, & \text{if } P \notin \mathcal{F}_\psi,
  \end{cases}
\end{equation}
and move $e_j$ to the front, leaving the other symbols in their relative
order. The priority of a ledger transition is the maximum over its serialized
block $S\cdot\#$. Every block ends in $\#$, so this maximum belongs to
$\{1,\ldots,2m\}$. Under our \emph{maximum-even parity convention}, an
infinite run is accepted if and only if the largest priority occurring
infinitely often is even.
\end{definition}

\begin{lemma}[Correctness of the event parity record]\label{lem:ledger-lar}
For every infinite stream of event sets $S_0 S_1 \cdots \in (2^E)^\omega$ and
every initial permutation $\pi^0$ of $E_{\#}$, the event latest-appearance
record accepts if and only if $\mathcal{A}_\psi$ holds.
\end{lemma}

\begin{proof}
Let $I \subseteq E_{\#}$ be the set of symbols occurring infinitely often in the
serialized symbol stream, and set $k := |I|$. Because $\#$ appears at the end of
every block, $\# \in I$ and $k \ge 1$ (covering even streams in which no event
of $E$ recurs). Choose a point in the serialized stream after all symbols in
$E_{\#} \setminus I$ have ceased to occur and every symbol in $I$ has occurred at
least once more. From that point onward, the prefix $\{e_1, \ldots, e_k\}$ of the
permutation $\pi$ is invariantly equal to $I$: every incoming symbol belongs to
$I$, so no hit ever occurs at an index $j > k$. Furthermore, index $k$ must be
hit infinitely often: if $j \le k - 1$ held eventually, the symbol occupying
position $k$ would remain frozen there forever and never occur again,
contradicting its membership in $I$.

At every sufficiently late hit of index $k$, the active prefix in
\eqref{eq:ledger-lar-priority} is $P = \{e_1, \ldots, e_k\} = I$. Meanwhile,
hits at indices $j < k$ emit priorities at most $2(k-1) = 2k - 2$. Consequently,
the maximum infinitely recurring symbol-level priority is $2k$ when
$I \in \mathcal{F}_\psi$, and $2k - 1$ when $I \notin \mathcal{F}_\psi$. Thus
the symbol-level stream satisfies the maximum-even parity condition if and only
if $I \in \mathcal{F}_\psi$, which is precisely $\mathcal{A}_\psi$.

Finally, aggregating each nonempty block of length at most $m$ into its block
maximum leaves the $\limsup$ of the priority sequence unchanged: once all
finitely occurring priorities strictly exceeding the true $\limsup$ have
vanished, no block maximum can exceed it, and infinitely many blocks contain a
step attaining it.
\end{proof}

\subsection{The language of a reachable residual}
\label{subsec:ledger-alignment}

\begin{definition}[Admissible annotated residual]\label{def:admissible-residual}
Write $h_{\mathrm{aux}}$ for the tuple of all ledger registers other than $r$,
optionally augmented by the event-order permutation $\pi$ of
Definition~\ref{def:event-lar}. A pair $(r, h_{\mathrm{aux}})$ is
\emph{admissible} if it is reachable from the canonical initial configuration of
\eqref{eq:ledger-initial} (and $\pi^0$) along some finite word
$u \in (2^\Sigma)^*$. Denote by $L(r, h_{\mathrm{aux}}) \subseteq (2^\Sigma)^\omega$
the set of infinite suffix words $w$ whose deterministic continuation from
$(r, h_{\mathrm{aux}})$ satisfies $\mathcal{A}_\psi$ (or equivalently, by
Lemma~\ref{lem:ledger-lar}, the maximum-even parity condition).
\end{definition}

\begin{proposition}[Residual alignment]\label{prop:ledger-alignment}
Every admissible pair $(r, h_{\mathrm{aux}})$ satisfies
\begin{equation}\label{eq:ledger-alignment}
  L(r, h_{\mathrm{aux}}) \;=\; \{w \in (2^\Sigma)^\omega : w \models r\}.
\end{equation}
\end{proposition}

\begin{proof}
Pick a finite word $u \in (2^\Sigma)^*$ driving the initial configuration to
$(r, h_{\mathrm{aux}})$, so $r = \partial_u\psi$. Because the ledger and LAR
updates are completely deterministic, running the system on $uw$ passes through
$(r, h_{\mathrm{aux}})$ after prefix $u$ and thereafter executes the exact
continuation run from $(r, h_{\mathrm{aux}})$ on $w$. Since $\Inf$, $\Fin$, and
maximum recurring priorities are invariant under prepending or removing any
finite prefix of transitions, Theorem~\ref{thm:ledger-correct},
Lemma~\ref{lem:ledger-lar}, and \eqref{eq:ledger-derivative-semantics} yield
\[
  w \in L(r, h_{\mathrm{aux}})
  \;\Longleftrightarrow\;
  uw \models \psi
  \;\Longleftrightarrow\;
  w \models \partial_u\psi
  \;\Longleftrightarrow\;
  w \models r.
  \qedhere
\]
\end{proof}

Two prefixes can reach the same residual with different auxiliary records.
Proposition~\ref{prop:ledger-alignment} shows that both records accept the same
suffix language. Its reachability hypothesis ensures that the ordinary
residual and the registers come from a common prefix.
When embedded inside strategic reasoning in Section~\ref{sec:cyclic}, the full
history record is updated deterministically from the observed truth type
$t \in 2^{B_o}$ at each modal transition. Because no candidate $(M, N)$ is chosen
by the coalition during play, the quantifier prefix
$\exists f_C\,\forall \pi\,\exists (M, N)$ is respected, and pure perfect-recall
strategies can reconstruct the deterministic history record uniquely from the
observed state sequence.

\section{The cyclic refutation calculus}
\label{sec:cyclic}

We now combine the one-step strategic unfoldings of Section~\ref{sec:derivatives},
the local coalition rules and canonical action tables of Section~\ref{sec:onestep},
and the deterministic formula ledger and event LAR of Section~\ref{sec:ledger}
into a complete cyclic refutation system for full $\ATL$. All priorities used in
the trace condition belong to the explicit proof syntax, and soundness and
finite-model completeness are proved directly via a parity model-evaluation game
and finite-memory regularization of proof search.

\subsection{The syntax graph and its evaluation game}
\label{subsec:cyclic-evaluation}

Each strategic occurrence in the input has a fixed source identifier $o$ with
coalition $C$, objective $\psi$, and frozen tests $B_o$. A nested strategic
test refers to its source in the input, with the sign supplied by the guard.
Repeated copies of that guard reuse the same source. By
Theorem~\ref{thm:ledger-correct} and Lemma~\ref{lem:ledger-lar} over
$\Sigma = B_o$, package the complete deterministic history record of $o$ as a
finite state space $H_o$ with initial record $h^0_o$, deterministic transition
map
\[
  u_o : H_o \times 2^{B_o} \longrightarrow H_o,
\]
and stored priority accessor $c_o : H_o \to \mathbb{N}$. Specifically, each
$h = (r, h_{\mathrm{aux}}, c) \in H_o$ stores the current ordinary residual $r$,
all parallel ledger registers $(z_M, a_{u,N}, c_{v,M})$, the event-order
permutation $\pi$ over $E_{\#}$, and the integer priority $c = c_o(h)$ emitted
by the transition that produced $h$. Set $c_o(h^0_o) := 0$ at initialization. By
Definition~\ref{def:event-lar}, every post-update record $h' = u_o(h, t)$ has
strictly positive stored priority $c_o(h') \in \{1, \ldots, 2m\}$. Storing the
priority emitted by the \emph{preceding} transition shifts the infinite priority
sequence by one position and therefore leaves the maximum-even parity condition
unchanged. Retaining $r$ inside $h$ allows $z_M$ to reset to $V_M r'$ upon
failure, while displaying $r$ separately in proof labels makes its
original-language meaning explicit.

Only \emph{reachable} pairs
\[
  (r, h) \in \mathcal{R}_o
  \;:=\;
  \bigl\{(\partial_u\psi,\, u_o^*(h^0_o, u)) : u \in (2^{B_o})^*\bigr\}
\]
are admitted in the calculus, where $u_o^*$ is the finite-word extension of
$u_o$. By Proposition~\ref{prop:ledger-finite} and finiteness of $E_{\#}$,
$\mathcal{R}_o$ is finite and closed under the joint step
$(r, h) \mapsto (\partial_t r, u_o(h, t))$. By
Proposition~\ref{prop:ledger-alignment}, the suffix language accepted from $h$
is $\{w \in (2^{B_o})^\omega : w \models r\}$.

For each $(r, h) \in \mathcal{R}_o$ and sign $\epsilon \in \{+, -\}$, introduce
the annotated strategic label $K^{\epsilon}_{o,r,h}$, whose \emph{erasure} to
the original $\ATL$ language is
\[
  \bigl|K^{+}_{o,r,h}\bigr| := \coal{C}r,
  \qquad
  \bigl|K^{-}_{o,r,h}\bigr| := \neg\coal{C}r.
\]
Writing $\SignedP{+}{C} := \Pos{C}$ and $\SignedP{-}{C} := \Neg{C}$, define the
one-step unfolding body of $K^{\epsilon}_{o,r,h}$ by
\begin{equation}\label{eq:cyclic-body}
  \body\bigl(K^{\epsilon}_{o,r,h}\bigr)
  \;:=\;
  \bigvee_{t \in 2^{B_o}}
  \Bigl(\chi_t^{\sharp} \;\land\;
        \SignedP{\epsilon}{C} K^{\epsilon}_{o,\, \partial_t r,\, u_o(h, t)}\Bigr),
\end{equation}
where $(-)^{\sharp}$ converts a state formula to NNF and replaces every
outermost positive or negative strategic occurrence $o' = (C', \psi')$ by its
initial annotated label $K^{+}_{o', \psi', h^0_{o'}}$ or
$K^{-}_{o', \psi', h^0_{o'}}$. Define the \emph{strategic nesting depth}
$\sd(\xi)$ of formulas by $\sd(p) = \sd(\bot) = \sd(\top) = 0$, preservation
under $\neg$ and $X$, maximum over binary connectives, and
$\sd(\coal{C}\psi) = 1 + \sd(\psi)$. Every nested source $o'$ encountered inside
a guard $\chi_t^{\sharp}$ of $o$ has strictly smaller strategic nesting depth
than $o$. Assign unfolding priorities to recursive labels by
\begin{equation}\label{eq:cyclic-sign-priority}
  \Omega\bigl(K^{+}_{o,r,h}\bigr) := c_o(h),
  \qquad
  \Omega\bigl(K^{-}_{o,r,h}\bigr) := c_o(h) + 1.
\end{equation}
Incrementing by $1$ in the negative case preserves priority ordering while
reversing parity. After every update, both
$c_o(u_o(h,t)) \ge 1$ and $c_o(u_o(h,t)) + 1 \ge 2$ strictly dominate neutral
priority $0$.

For a root formula $\eta$, form the graph $\mathcal V_\eta$ starting at
$\eta^\sharp$. Use one vertex for each reachable label
$K^\epsilon_{o,r,h}$, with $r$ represented by its Boolean class. Attach
its finite unfolding body, giving each Boolean, modal, and literal occurrence
its address within that body. The operand of a modality points back to the
vertex for its argument label. Guard occurrences of a nested source point
to its initial vertex with the indicated sign. Thus a return to a previously
visited label reuses its body. Distinct modal positions keep their own
addresses even when their arguments coincide. Every literal occurrence
retains its proposition name and sign.

\begin{lemma}[Static acyclicity]\label{lem:static-acyclic}
Removing all outgoing modal edges $\SignedP{\epsilon}{C} v \to v$ from
$\mathcal{V}_\eta$ yields a finite directed acyclic graph.
\end{lemma}

\begin{proof}
In \eqref{eq:cyclic-body}, every transition from $K^{\epsilon}_{o,r,h}$ to
another label of the \emph{same} source $o$ passes through the modal operator
$\SignedP{\epsilon}{C}$. Any non-modal path from $K^{\epsilon}_{o,r,h}$ to
another recursive label enters a guard $\chi_t^{\sharp}$ and therefore lands at
a source $o'$ of strictly smaller strategic nesting depth. Since intervening
Boolean syntax trees are finite and acyclic, any modal-free cycle would have to
decrease strategic nesting depth strictly and yet return to its starting node,
which is impossible.
\end{proof}

Over any CGS $\mathcal{M}$ with state set $S$, $\mathcal{V}_\eta$ induces a
two-player \emph{evaluation parity game} between \emph{Verifier} and
\emph{Falsifier} on the arena $S \times \mathcal{V}_\eta$:
\begin{itemize}
\item At $(s, v_1 \lor v_2)$, Verifier moves to $(s, v_1)$ or $(s, v_2)$
  (priority $0$). At $(s, v_1 \land v_2)$, Falsifier moves to $(s, v_1)$ or
  $(s, v_2)$ (priority $0$).
\item At a recursive label $K=K^\epsilon_{o,r,h}$, the only move is from
  $(s,K)$ to $(s,\body(K))$, with priority $\Omega(K)$ as in
  \eqref{eq:cyclic-sign-priority}.
\item At $(s, \Pos{C}v)$, Verifier selects $a_C \in \Act_C(s)$, Falsifier
  responds with $a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s)$, and play
  moves to $(\delta(s, a_C, a_{\Ag \setminus C}), v)$ (priority $0$).
\item At $(s, \Neg{C}v)$, Falsifier selects $a_C \in \Act_C(s)$, Verifier
  responds with $a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s)$, and play
  moves to $(\delta(s, a_C, a_{\Ag \setminus C}), v)$ (priority $0$).
\item Terminal positions $(s, \top)$, $(s, p)$ with $s \in V(p)$, and
  $(s, \neg p)$ with $s \notin V(p)$ are immediate wins for Verifier. The
  complementary leaves and $(s, \bot)$ are immediate wins for Falsifier.
\end{itemize}
Verifier wins an infinite play if and only if the maximum priority occurring
infinitely often is even. Although $S \times \mathcal{V}_\eta$ is infinite when
$S$ is infinite, its priority set is finite. The evaluation game therefore has
positional determinacy on both players' winning regions (Emerson--Jutla
\cite{EJ91} and Zielonka \cite{Zie98}).

\begin{lemma}[Evaluation adequacy]\label{lem:cyclic-evaluation}
For every CGS $\mathcal{M}$, state $s \in S$, and syntax position
$v \in \mathcal{V}_\eta$, Verifier wins the evaluation parity game from $(s, v)$
if and only if $\mathcal{M}, s \models |v|$, where $|v|$ denotes the erasure of
$v$ to an ordinary $\ATL$ state formula.
\end{lemma}

\begin{proof}
We induct on the strategic nesting depth of sources, proving the equivalence
simultaneously for all reachable labels $(r, h) \in \mathcal{R}_o$ of a source
$o = (C, \psi)$ and then extending immediately across Boolean combinations and
one-step modalities $\Pos{C}, \Neg{C}$ via \eqref{eq:one-step-semantics}.

Fix a source $o = (C, \psi)$ and assume the equivalence holds for all strictly
lower-depth sources occurring in the guards $\chi_t^{\sharp}$ ($t \in 2^{B_o}$).
Note first that if Falsifier ever steers play from $\body(K^{\epsilon}_{o,r,h})$
into a guard $\chi_t^{\sharp}$, play enters strictly lower-depth syntax and can
never return to $o$. Thus any infinite play changes active sources only
finitely many times, so priorities emitted before the final source change do not
affect its maximum infinitely recurring priority. At any state $s \in S$,
exactly one truth type $t(s) := \{\alpha \in B_o : \mathcal{M}, s \models \alpha\}$
is realized. By the induction hypothesis on $\chi_t^{\sharp}$, choosing any
disjunct $t \neq t(s)$ in \eqref{eq:cyclic-body} allows Falsifier to win inside
$\chi_t^{\sharp}$, whereas choosing $t = t(s)$ forces Falsifier to continue into
$\SignedP{\epsilon}{C} K^{\epsilon}_{o, \partial_{t(s)} r, u_o(h, t(s))}$ to
avoid losing inside $\chi_{t(s)}^{\sharp}$. Thus strategic play within $o$
reduces to the synchronous product of $\mathcal{M}$ with the deterministic
history update $u_o$.

For a positive label $K^{+}_{o,r,h}$, every step
in this product lets Verifier choose $a_C \in \Act_C(s)$, lets Falsifier choose
$a_{\Ag \setminus C} \in \Act_{\Ag \setminus C}(s)$, updates $(r, h)$ to
$(\partial_{t(s)} r, u_o(h, t(s)))$, and emits priority
$c_o(u_o(h, t(s))) \in \{1, \ldots, 2m\}$ at the next unfolding (dominating all
intervening $0$s). By Proposition~\ref{prop:ledger-alignment}, an infinite
product play satisfies the maximum-even parity condition if and only if the
induced path satisfies $r$. If $\mathcal{M}, s_0 \models \coal{C}r$, a winning
perfect-recall strategy $f_C$ lifts directly to Verifier's choices along the
observed state history $s_0 \cdots s_k$ (revealing $a_C$ to Falsifier at each
step merely tests universal quantification over $a_{\Ag \setminus C}$).
Conversely, if Verifier wins from $(s_0, K^{+}_{o,r,h})$, fix a positional
winning strategy for Verifier on the parity product. At each step its choice
$a_C$ depends only on $(s_k, h_k)$, and since $h_k = u_o^*(h, t(s_0)\cdots t(s_{k-1}))$
is uniquely determined by the state prefix $s_0 \cdots s_k$, this induces a
well-defined pure perfect-recall winning strategy for $\coal{C}r$ from $s_0$.

For a negative label we again restrict to the realized types. On the resulting
product the two players exchange their roles in the action choices, and adding
one to each unfolding priority complements the parity condition. The auxiliary
positive and negative products are therefore dual from the same $(s,r,h)$.
Positional determinacy identifies the winning states for the negative label
with the complement of those for $\coal{C}r$.
\end{proof}
\subsection{Saturation and cyclic derivations}
\label{subsec:cyclic-rules}

A \emph{prestate} is a finite subset $\Gamma \subseteq \mathcal{V}_\eta$. A
\emph{saturated expansion record} of $\Gamma$ is a pair
$\mathcal{D} = (\Delta, \lambda)$ constructed by choosing, via a selector map
$\lambda$, one operand $\lambda(v_1 \lor v_2) \in \{v_1, v_2\}$ for every
disjunction encountered, and closing $\Gamma$ minimally under:
\begin{itemize}
\item both operands $v_1, v_2$ of every conjunction $v_1 \land v_2 \in \Delta$;
\item the selected operand $\lambda(v_1 \lor v_2)$ of every disjunction
  $v_1 \lor v_2 \in \Delta$; and
\item the unfolding body $\body(K^{\epsilon}_{o,r,h})$ of every recursive label
  $K^{\epsilon}_{o,r,h} \in \Delta$,
\end{itemize}
halting expansion at modal nodes $\SignedP{\epsilon}{C} v$ and leaves, subject
to local consistency: no leaf of $\Delta$ may be labeled $\bot$, and no two
literal positions in $\Delta$ may bear opposite signs of the same proposition.
Here and below $p\in\Delta$ means that some supported position is labeled $p$,
and likewise for $\neg p$. By Lemma~\ref{lem:static-acyclic}, every closure
terminates in finitely many steps, yielding an effective finite family
$\FE(\Gamma)$ of saturated expansion records. Two records with identical support
$\Delta$ but distinct selector maps $\lambda$ induce distinct static trace graphs
and remain distinct elements of $\FE(\Gamma)$.

The calculus alternates two inference rules. At a prestate
$\Gamma$, the \emph{static saturation rule} branches over all consistent
expansions according to
\begin{equation}\label{eq:cyclic-saturation}
  \frac{\Refute(\mathcal{D}) \quad \bigl(\mathcal{D} \in \FE(\Gamma)\bigr)}
       {\Refute(\Gamma)}.
\end{equation}
When $\FE(\Gamma) = \varnothing$, \eqref{eq:cyclic-saturation} has zero premises
and closes the branch immediately. Note that computing $\FE(\Gamma)$ performs
only propositional decomposition and one-step recursive unfolding, without
querying temporal or strategic satisfiability.

Second, at a saturated record $\mathcal{D} = (\Delta, \lambda)$, an applicable
\emph{coalition rule instance} $\iota$ selects distinct modal syntax positions
occurring in $\Delta$ conforming either to \eqref{eq:C1} (with $k \ge 0$
pairwise disjoint positive coalitions, including the $k=0$ empty instance) or to
\eqref{eq:C2} (with pairwise disjoint positive coalitions contained in the
distinguished dual coalition $D \subseteq \Ag$, plus universal duals). Recording
the exact selected syntax-position identities (each selected at most once) makes
the set of applicable instances at $\mathcal{D}$ finite. Writing
$\Gamma_\iota \subseteq \mathcal{V}_\eta$ for the set of argument positions of
the modalities selected by $\iota$, the \emph{one-step coalition transition rule}
is
\begin{equation}\label{eq:cyclic-coalition}
  \frac{\Refute(\Gamma_\iota)}
       {\Refute(\mathcal{D})}.
\end{equation}
For the $k=0$ instance of \eqref{eq:C1}, $\Gamma_\iota = \varnothing$. Since $\FE(\varnothing) = \{(\varnothing, \varnothing)\}$ is nonempty, the
neutral self-loop on $\varnothing$ carries no formula trace and can never close
a refutation.

\begin{definition}[Cyclic derivation]\label{def:cyclic-derivation}
A \emph{cyclic derivation} rooted at a prestate $\Gamma_0 \subseteq \mathcal{V}_\eta$
is a finite rooted bipartite directed multigraph whose vertices are partitioned
into \emph{prestate nodes} and \emph{saturated nodes}:
\begin{itemize}
\item Every prestate node is labeled by a prestate $\Gamma$ and has, for each
  $\mathcal{D} \in \FE(\Gamma)$, precisely one outgoing expansion edge to a
  saturated node whose expansion record is $\mathcal{D}$ (leaving prestate nodes with
  $\FE(\Gamma) = \varnothing$ as childless leaves).
\item Every saturated node is labeled by a pair $(\mathcal{D}, \iota)$, where
  $\iota$ is a single chosen applicable coalition rule instance at $\mathcal{D}$,
  and has a single outgoing coalition edge $\mathcal{D} \xrightarrow{\iota} \Gamma_\iota$
  to a prestate node labeled by $\Gamma_\iota$.
\end{itemize}
Distinct graph vertices may carry identical prestate or saturated labels.
\end{definition}

\subsection{Traces and soundness}
\label{subsec:cyclic-traces}

Inside a saturated record $\mathcal{D} = (\Delta, \lambda)$, a \emph{static
path} $\rho$ is a directed walk in $\Delta$ following conjunction edges
$v_1 \land v_2 \to v_i$ ($i \in \{1,2\}$), $\lambda$-prescribed disjunction
edges $v_1 \lor v_2 \to \lambda(v_1 \lor v_2)$, and recursive unfolding edges
$K^{\epsilon}_{o,r,h} \to \body(K^{\epsilon}_{o,r,h})$, without traversing any
modal edge. By Lemma~\ref{lem:static-acyclic}, all static paths are finite and
uniformly bounded in length across $\mathcal{V}_\eta$. Define the \emph{color}
(priority) of a static path $\rho$ by
\[
  \col(\rho)
  \;:=\;
  \max\Bigl(\{0\} \cup
      \bigl\{\Omega(K^{\epsilon}_{o,r,h}) :
             \rho \text{ traverses the unfolding edge of }
             K^{\epsilon}_{o,r,h}\bigr\}\Bigr).
\]
Only unfolding edges actually traversed along $\rho$ contribute to $\col(\rho)$.

The edges of a cyclic derivation carry the following colored trace
transitions $(u,v,c)$.\nopagebreak[4]
\begin{itemize}
\item Along an expansion edge $\Gamma \to \mathcal{D}$, the trace transitions
  are $\{(v, v, 0) : v \in \Gamma\}$.
\item Along a coalition edge $\mathcal{D} \xrightarrow{\iota} \Gamma_\iota$, the
  trace transitions consist of all triples
  \begin{equation}\label{eq:cyclic-triple}
    \bigl(u,\, v,\, \col(\rho)\bigr)
  \end{equation}
  where $\rho$ is a static path (possibly of length zero) in $\mathcal{D}$ from
  $u \in \Delta$ to some modal position $w = \SignedP{\epsilon}{C} v \in \Delta$
  selected by $\iota$, and $v \in \Gamma_\iota$ is \emph{that specific modal
  position's own argument}.
\end{itemize}
Two subtleties in \eqref{eq:cyclic-triple} are essential: distinct static paths
between the same $(u, w)$ may carry different colors and are all retained
with their individual colors. The provenance
restriction linking $w$ to its own argument $v$ forbids a trace from jumping
across distinct simultaneously active modalities in $\iota$.

\begin{definition}[Bad trace and closed cyclic derivation]\label{def:cyclic-closed}
Let $\beta$ be an infinite branch of a cyclic derivation. An \emph{infinite
trace} along $\beta$ is a sequence of supported positions and edge transitions
$(u_0, u_1, c_0), (u_1, u_2, c_1), \ldots$ conforming to the trace relations of
a suffix $\beta_{\ge N}$ ($N \ge 0$). The trace is \emph{bad} if the maximum
color occurring infinitely often in $c_0, c_1, \ldots$ is \emph{odd}. A cyclic
derivation is \emph{closed} (and called a \emph{cyclic refutation} of its root)
if every finite maximal branch terminates at a prestate $\Gamma$ with
$\FE(\Gamma) = \varnothing$, and every infinite branch admits at least one bad
infinite trace:
\[
  \forall\text{ infinite branches } \beta\;\;
  \exists\text{ bad tail trace along } \beta.
\]
\end{definition}

\begin{theorem}[Soundness]\label{thm:cyclic-sound}
If a prestate $\Gamma_0 \subseteq \mathcal{V}_\eta$ admits a finite closed
cyclic derivation, then $\{|v| : v \in \Gamma_0\}$ is not jointly satisfiable in
any concurrent game structure.
\end{theorem}

\begin{proof}
Suppose toward a contradiction that $\mathcal{G}$ is a finite closed cyclic
derivation rooted at $\Gamma_0$, while some state $s_0$ of a CGS $\mathcal{M}$
satisfies $|v|$ for all $v \in \Gamma_0$. By Lemma~\ref{lem:cyclic-evaluation},
$(s_0, v)$ lies in Verifier's winning region $W \subseteq S \times \mathcal{V}_\eta$
for every $v \in \Gamma_0$. By positional determinacy of finite-priority parity
games, fix a single positional winning strategy $g$ for Verifier on the entire
region $W$.

We step inductively down $\mathcal{G}$, maintaining at each visited prestate
node (labeled $\Gamma$) and saturated node (labeled $(\mathcal{D}, \iota)$) a
model state $s \in S$ such that $\{s\} \times \Gamma \subseteq W$ and
$\{s\} \times \Delta \subseteq W$, respectively:
\begin{enumerate}[label=\arabic*.]
\item At a prestate node $\Gamma$ with $\{s\} \times \Gamma \subseteq W$, form
  $\mathcal{D} = (\Delta, \lambda)$ by letting $\lambda(v_1 \lor v_2) := g(s, v_1 \lor v_2)$
  at every encountered disjunction $(s, v_1 \lor v_2) \in W$. Since $g$ is
  winning on $W$, closure under conjunction operands, $g$-selected disjuncts,
  and deterministic label unfoldings stays entirely inside $W$. In particular,
  $\Delta$ cannot contain $\bot$ or $\{p, \neg p\}$, so $\mathcal{D} \in \FE(\Gamma)$
  is one of the expansion children in $\mathcal{G}$, and we step
  to $(\mathcal{D}, s)$.
\item At a saturated node $(\mathcal{D}, \iota)$ with $\{s\} \times \Delta \subseteq W$,
  let $\Pos{C_1}v_1, \ldots, \Pos{C_k}v_k \in \Delta$ be the positive modal
  positions selected by $\iota$. For each $1 \le i \le k$, let
  $a_{C_i} := g(s, \Pos{C_i}v_i) \in \Act_{C_i}(s)$; since $C_1, \ldots, C_k$
  are pairwise disjoint, these combine into a partial move on
  $\bigcup_{i=1}^k C_i$. If $\iota$ is an instance of \eqref{eq:C1} (including
  $k=0$), extend arbitrarily to a joint action $\sigma$ at $s$. If $\iota$ is
  an instance of \eqref{eq:C2} with distinguished dual position
  $\Neg{D}w_0 \in \Delta$, then $\bigcup_{i=1}^k C_i \subseteq D$; extend the
  combined move arbitrarily to $a_D \in \Act_D(s)$ and pair it with Verifier's
  response $a_{\Ag \setminus D} := g(s, \Neg{D}w_0, a_D)$ to form $\sigma$. Set
  $s' := \delta(s, \sigma)$. For every selected positive position $\Pos{C_i}v_i$,
  $\sigma$ restricts to $g$'s move on $C_i$ against a legal Falsifier move on
  $\Ag \setminus C_i$; for $\Neg{D}w_0$, $\sigma$ pairs Falsifier's move $a_D$
  with $g$'s response; and for every selected universal dual $\Neg{\Ag}u_h$,
  $\sigma$ is a legal Falsifier move on $\Ag$ (with trivial empty response).
  Hence every transition to $(s', v)$ ($v \in \Gamma_\iota$) is a $g$-consistent
  evaluation step, ensuring $\{s'\} \times \Gamma_\iota \subseteq W$.
\end{enumerate}

Because $\FE(\Gamma)$ is nonempty at every reached prestate, this process never
terminates at a leaf and therefore traces an infinite branch $\beta$ through
$\mathcal{G}$. Consider any infinite tail trace along $\beta$. Splicing together
the witnessed static paths $\rho$ of its coalition steps \eqref{eq:cyclic-triple}
with the corresponding transitions $s \to s'$ constructed above produces an
infinite play of the evaluation parity game in which every disjunction choice
and every modal move conforms to Verifier's winning strategy $g$. Consequently,
the maximum infinitely recurring unfolding priority along this play is even.
Because static path lengths in $\mathcal{V}_\eta$ are uniformly bounded,
aggregating each static segment into its maximum $\col(\rho)$ preserves the
maximum infinitely recurring priority, so the trace color sequence also has even
$\limsup$ and is not bad. Thus $\beta$ admits no bad trace, contradicting
closure of $\mathcal{G}$.
\end{proof}

\subsection{Proof search and finite countermodels}
\label{subsec:cyclic-completeness}

To prove completeness and extract finite countermodels, associate with any root
prestate $\Gamma_0 \subseteq \mathcal{V}_\eta$ a finite two-player
\emph{proof-search game} between \emph{Builder} (aiming to construct a
countermodel) and \emph{Refuter} (aiming to construct a closed cyclic
refutation):
\begin{itemize}
\item At a prestate $\Gamma$, Builder chooses a saturated record
  $\mathcal{D} \in \FE(\Gamma)$; if $\FE(\Gamma) = \varnothing$, Builder is
  stuck and Refuter wins immediately.
\item At a saturated record $\mathcal{D}$, Refuter chooses an applicable
  coalition rule instance $\iota$ and moves to $\Gamma_\iota$. The $k=0$ instance
  of \eqref{eq:C1} is always available.
\item Along an infinite play, Refuter wins if and only if the induced sequence
  of expansion and coalition edges admits a bad tail trace in the sense of
  Definition~\ref{def:cyclic-closed}. Builder wins every other infinite play.
\end{itemize}

\begin{lemma}[Finite-memory determinacy of proof search]\label{lem:cyclic-search}
The proof-search game from $\Gamma_0$ is determined, and its winner has a
finite-memory winning strategy. Moreover, Refuter wins from $\Gamma_0$ if and only
if $\Gamma_0$ admits a finite closed cyclic derivation.
\end{lemma}

\begin{proof}
Because $\mathcal{V}_\eta$ is finite, the arena of prestates $\Gamma$ and
saturated records $\mathcal{D}$ (together with the finitely many coalition
instances $\iota$ at each $\mathcal{D}$) is finite. Refuter's infinite winning
condition is $\omega$-regular: a finite nondeterministic parity automaton over
the finite alphabet of game edges can idle over an arbitrary finite prefix,
nondeterministically latch onto a supported syntax position, step along valid
colored trace triples \eqref{eq:cyclic-triple}, and accept precisely when the
maximum infinitely recurring color is odd (rejecting runs that idle forever).
By standard determinacy of finite-arena $\omega$-regular games (Gurevich--Harrington
\cite{GH82}, with a related tableau construction in \cite[Section~5]{CKP11}), the game
is determined and its winner possesses a finite-memory winning strategy. Notice
that determinization of the trace automaton is invoked solely here in the
\emph{metatheorem} establishing finite-memory determinacy, never as a premise of
an inference rule.

If Refuter has a finite-memory winning strategy with finite memory set $M_R$,
taking the finite reachable subgraph of strategy states $(\Gamma, m)$ and
$(\mathcal{D}, m)$ ($m \in M_R$)---retaining all Builder branches
$\mathcal{D} \in \FE(\Gamma)$ at prestates and Refuter's single prescribed
instance $\iota(\mathcal{D}, m)$ at saturated nodes---produces a finite cyclic
derivation whose branches are all Refuter-winning plays and hence closed.
Conversely, any finite closed cyclic derivation directly defines a finite-memory
winning strategy for Refuter using its own vertex set as memory.
\end{proof}

\begin{lemma}[Memory-preserving one-step CGS realization]
\label{lem:cyclic-memory-realization}
Suppose Builder has a finite-memory winning strategy $f$ in the proof-search
game from $\Gamma_0$. Let $X$ be the finite set of reachable pairs
$x = (\mathcal{D}, m)$ consisting of a saturated expansion record
$\mathcal{D} = (\Delta, \lambda)$ and Builder's current memory state $m$ upon
entering $\mathcal{D}$. For every applicable coalition rule instance $\iota$ at
$\mathcal{D}$, let $y_\iota(x) \in X$ denote the unique state reached when
Refuter plays $\iota$ (moving to $\Gamma_\iota$) and Builder responds with the
saturated expansion and memory update prescribed by $f$. Then $X$ carries a
finite-action CGS structure whose every joint-action row $\sigma$ at $x \in X$
transitions to $\delta(x, \sigma) = y_{\iota_\sigma}(x)$ for a specific
applicable rule instance $\iota_\sigma$ containing all modal positions activated
by $\sigma$.
\end{lemma}

\begin{proof}
First observe that $y_\iota(x) = (\mathcal{D}', m') \in X$ is always well-defined:
if $\FE(\Gamma_\iota)$ were empty, Refuter could play $\iota$ at $x$ and win
immediately, contradicting that $f$ is winning for Builder. Moreover, by
definition of $\FE(\Gamma_\iota)$, the support $\Delta'$ of $\mathcal{D}'$
contains $\Gamma_\iota$.

At each $x = (\mathcal{D}, m) \in X$, enumerate the distinct positive modal
positions $\Pos{C_i}v_i \in \Delta$ ($0 \le i < n$), proper dual modal positions
$\Neg{D_j}w_j \in \Delta$ ($0 \le j < \ell$, $D_j \subsetneq \Ag$), and universal
dual modal positions $\Neg{\Ag}u_h \in \Delta$ ($0 \le h < m_0$), keeping
distinct syntax positions separate even if their displayed formulas coincide.
Apply the canonical modular action-table construction of Lemma~\ref{lem:onestep}
verbatim, assigning to each applicable position-indexed rule instance $\iota$ at
$\mathcal{D}$ the designated realizing point $x_\iota := y_\iota(x) \in X$. Each
joint action $\sigma$ determines a specific position-indexed rule instance
$\iota_\sigma$ activating all $i \in I(\sigma)$ (including all empty-coalition
positions), the unique activated proper dual $j(\sigma)$ when present, and all
universal duals, and sets $\delta(x, \sigma) := y_{\iota_\sigma}(x)$.
\end{proof}

\begin{lemma}[Countermodel truth lemma]\label{lem:cyclic-truth}
If Builder has a finite-memory winning strategy $f$ from $\Gamma_0$, then there
exist a finite CGS $\mathcal{M}$ (with finite action sets) and a state
$x_0 \in X$ such that $\mathcal{M}, x_0 \models |v|$ for every $v \in \Gamma_0$.
\end{lemma}

\begin{proof}
Equip the finite state set $X$ of Lemma~\ref{lem:cyclic-memory-realization} with
the propositional valuation
\[
  V(p) := \bigl\{x = (\mathcal{D}, m) \in X : p \in \Delta\bigr\}
  \qquad (p \in \Prop).
\]
By local consistency of saturated records, if $\neg p \in \Delta$ then
$p \notin \Delta$, so $x \notin V(p)$.

We define a uniform Verifier strategy in the evaluation parity game on
$X \times \mathcal{V}_\eta$ from all \emph{supported} positions
$\{(x, v) : x = (\mathcal{D}, m) \in X,\; v \in \Delta\}$:
\begin{itemize}
\item At $(x, v_1 \lor v_2)$ with $v_1 \lor v_2 \in \Delta$, Verifier moves to
  $\bigl(x, \lambda(v_1 \lor v_2)\bigr)$, which remains in $\Delta$. (At
  conjunctions and recursive unfoldings, all successors automatically remain in
  $\Delta$; supported leaves $\top, p, \neg p$ win immediately, and $\bot \notin \Delta$.)
\item At $(x, \Pos{C_i}v_i)$ (with position index $0 \le i < n$), Verifier plays
  the coordinated move $\sigma_a = i$ for all $a \in C_i$. Against any Falsifier
  move on $\Ag \setminus C_i$, index $i$ is active in the resulting joint action
  $\sigma$, so $\Pos{C_i}v_i$ is selected by $\iota_\sigma$ and its own argument
  $v_i$ belongs to $\Gamma_{\iota_\sigma} \subseteq \Delta'$, keeping
  $(\delta(x, \sigma), v_i) = (y_{\iota_\sigma}(x), v_i)$ supported.
\item At $(x, \Neg{D_j}w_j)$ ($D_j \subsetneq \Ag$, index $0 \le j < \ell$),
  after Falsifier plays any move on $D_j$, Verifier plays the modular complement
  response of Lemma~\ref{lem:onestep} on $\Ag \setminus D_j \neq \varnothing$ to
  force $j(\sigma) = j$. Thus $\Neg{D_j}w_j$ is the distinguished dual of
  $\iota_\sigma$ and $w_j \in \Gamma_{\iota_\sigma} \subseteq \Delta'$ remains
  supported at $y_{\iota_\sigma}(x)$.
\item At $(x, \Neg{\Ag}u_h)$, Verifier's empty response leaves Falsifier's joint
  move $\sigma$, and every $\iota_\sigma$ selects all universal duals, so
  $u_h \in \Gamma_{\iota_\sigma} \subseteq \Delta'$ remains supported at
  $y_{\iota_\sigma}(x)$.
\end{itemize}

Thus Verifier never loses at a finite terminal node. Now consider any infinite
evaluation play starting from a supported position $(x_1, v^{(1)})$ consistent
with this Verifier strategy. By Lemma~\ref{lem:static-acyclic}, the play must
traverse infinitely many modal transitions
\[
  (x_1, v^{(1)}) \;\leadsto\; (x_1, w^{(1)}) \;\xrightarrow{\sigma^{(1)}}\;
  (x_2, v^{(2)}) \;\leadsto\; (x_2, w^{(2)}) \;\xrightarrow{\sigma^{(2)}}\; \cdots,
\]
where each segment $(x_q, v^{(q)}) \leadsto (x_q, w^{(q)})$ is a static path
$\rho_q$ inside $\mathcal{D}_q$, $w^{(q)}$ is a modal position selected by
$\iota_{\sigma^{(q)}}$ whose own argument is $v^{(q+1)}$, and
$x_{q+1} = y_{\iota_{\sigma^{(q)}}}(x_q)$. Consequently, the sequence of step
choices $\iota_{\sigma^{(1)}}, \iota_{\sigma^{(2)}}, \ldots$ together with
Builder's $f$-responses forms a valid $f$-guided suffix of the proof-search
game, and the positions $(v^{(q)}, v^{(q+1)}, \col(\rho_q))$ form an infinite
trace along it via \eqref{eq:cyclic-triple}. Because $x_1 = (\mathcal{D}_1, m_1) \in X$
is reachable under $f$ from $\Gamma_0$ with exact memory $m_1$, prepending a
reaching prefix yields a full $f$-compatible infinite play from $\Gamma_0$
having this trace as a tail trace. Since $f$ is a winning strategy for Builder,
no tail trace on this play can be bad. Hence the maximum color recurring
infinitely often in $\col(\rho_1), \col(\rho_2), \ldots$ is even. Because the
lengths of all static paths $\rho_q$ are uniformly bounded, the maximum
infinitely recurring priority of the underlying evaluation play is likewise
even, so Verifier wins.

By Lemma~\ref{lem:cyclic-evaluation}, every $x = (\mathcal{D}, m) \in X$
satisfies $|v|$ for all $v \in \Delta$. In particular, letting $x_0 = (\mathcal{D}_0, m_0) \in X$
be Builder's initial $f$-response at $\Gamma_0$, we have
$\Gamma_0 \subseteq \Delta_0$ and therefore $\mathcal{M}, x_0 \models |v|$ for
every $v \in \Gamma_0$.
\end{proof}

\begin{theorem}[Cyclic soundness and weak completeness]\label{thm:cyclic}
For every $\ATL$ state formula $\eta$, the following statements are equivalent:
\begin{enumerate}[label=(\arabic*)]
\item $\eta$ is unsatisfiable over all total, perfect-information, pure
  perfect-recall concurrent game structures;
\item Refuter wins the finite proof-search game rooted at $\{\eta^{\sharp}\}$;
\item $\{\eta^{\sharp}\}$ admits a finite closed cyclic derivation.
\end{enumerate}
Equivalently, an $\ATL$ state formula $\varphi$ is valid ($\models \varphi$) if
and only if $\{(\neg\varphi)^{\sharp}\}$ admits a finite closed cyclic
derivation.
\end{theorem}

\begin{proof}
$(2) \Leftrightarrow (3)$ is Lemma~\ref{lem:cyclic-search}.
$(3) \Rightarrow (1)$ is Theorem~\ref{thm:cyclic-sound} (since
$|\eta^{\sharp}| \equiv \eta$). Finally, if $(2)$ fails, finite-memory
determinacy (Lemma~\ref{lem:cyclic-search}) furnishes a finite-memory winning
strategy for Builder from $\{\eta^{\sharp}\}$, and Lemma~\ref{lem:cyclic-truth}
produces a finite CGS satisfying $|\eta^{\sharp}| \equiv \eta$, proving
$(1) \Rightarrow (2)$ by contraposition.
\end{proof}

\begin{corollary}[Finite-model property and cut-free effectiveness]
\label{cor:cyclic-finite-model}
Every satisfiable $\ATL$ state formula is satisfiable in a concurrent game
structure with finitely many states and finitely many available actions per
agent at every state. Moreover, the history-annotated cyclic refutation calculus
is effective, cut-free, sound, and weakly complete for full $\ATL$.
\end{corollary}

\begin{proof}
Immediate from Lemma~\ref{lem:cyclic-truth}, Proposition~\ref{prop:ledger-finite},
and Theorem~\ref{thm:cyclic}, observing that the rules
\eqref{eq:cyclic-saturation} and \eqref{eq:cyclic-coalition} introduce no cut
formulas outside $\mathcal{V}_\eta$. This completes the proof of
Theorem~\ref{thm:main-positive}.
\end{proof}

\section{Limits of axiomatization by state substitution}
\label{sec:lower-bound}

This section proves Theorem~\ref{thm:main-negative}. State substitution may
insert a strategic formula of arbitrary complexity at a variable. Its
contribution to the exposed temporal size of the enclosing path formula is
always zero. This yields a transformation of derivations that sends a
particular valid formula to $\bot$.

\subsection{Rule schemes and state contexts}
\label{subsec:lb-format}

Throughout this section, fix the finite nonempty agent set $\Ag$ and countably
infinite propositional variable set $\Prop$, and measure all syntactic
quantities directly on the primitive two-sorted grammar \eqref{eq:atl-grammar}:
\[
\begin{aligned}
  \varphi &::= p \;\mid\; \bot \;\mid\; \neg\varphi \;\mid\; (\varphi \land \varphi)
               \;\mid\; \coal{C}\psi,\\
  \psi    &::= \varphi \;\mid\; \neg\psi \;\mid\; (\psi \land \psi)
               \;\mid\; X\psi \;\mid\; (\psi U \psi),
\end{aligned}
\qquad (p \in \Prop,\; C \subseteq \Ag).
\]
All derived connectives ($\top, \lor, \to, \leftrightarrow, R, F, G$) are
treated as abbreviations expanded into \eqref{eq:atl-grammar}. Denote by
$\Forms(\ATL)$ and $\Formp(\ATL)$ the sets of state and path formulas. A
\emph{state substitution} is an arbitrary map $\sigma : \Prop \to \Forms(\ATL)$,
extended homomorphically and simultaneously to all state and path formulas
(substituted images $\sigma(p)$ are not re-substituted). Write
$\mathcal{M} \models \varphi$ when $\mathcal{M}, s \models \varphi$ holds at
every state $s$ of $\mathcal{M}$, and $\models \varphi$ for validity across all
CGSs.

\begin{definition}[Rule schemes over state formulas]
\label{def:lb-scheme}
A \emph{state-formula rule scheme} is a finite $(m+1)$-tuple ($m \ge 0$) of concrete
state formulas
\[
  \varrho \;=\;
  \frac{\alpha_1(p_1, \ldots, p_\ell),\; \ldots,\; \alpha_m(p_1, \ldots, p_\ell)}
       {\beta(p_1, \ldots, p_\ell)},
  \qquad \alpha_1, \ldots, \alpha_m, \beta \in \Forms(\ATL).
\]
Every state substitution $\sigma$ determines a rule instance
$\sigma\alpha_1, \ldots, \sigma\alpha_m / \sigma\beta$; zero-premise schemes
($m = 0$) are axiom schemes. A \emph{state-substitution calculus} $\mathsf{H}$
generates finite tree/sequence derivations using instances of a given family of
state-formula rule schemes together with, optionally, the theorem-level uniform
substitution rule $\theta / \sigma\theta$. The calculus $\mathsf{H}$ is
\emph{theorem-sound} if $\mathsf{H} \vdash \theta$ implies $\models \theta$ for
every $\theta \in \Forms(\ATL)$.
\end{definition}

Examples include modus ponens ($p,p\to q/q$), one-step necessitation
($p/\coal{\varnothing}Xp$), and invariance necessitation
($p/\coal{\varnothing}Gp$). The axiom schemes for $\ATLplain$ in \cite{GvD06}
also have this form. With $c$ coalition parameters there are at most
$2^{|\Ag|c}$ concrete choices of coalitions. The propositional
variables of each scheme range over state formulas.
We also accommodate global replacement rules in arbitrary state contexts. A
\emph{state context} $K[-]$ is a primitive-grammar state formula containing
precisely one occurrence of a fresh state-sort hole $[-]$ (whose path nesting
above $[-]$ is completely unrestricted). Call the hole \emph{syntactically
positive}, written $K^{+}[-]$, if it lies within the scope of an even number of
primitive negation symbols $\neg$. Consider the state-context congruence and
positive state-context monotonicity rules:
\begin{equation}\label{eq:lb-context-rules}
  \frac{\alpha \leftrightarrow \beta}
       {K[\alpha] \leftrightarrow K[\beta]},
  \qquad\qquad
  \frac{\alpha \to \beta}
       {K^{+}[\alpha] \to K^{+}[\beta]}.
\end{equation}
Here the premise $\alpha \leftrightarrow \beta$ or $\alpha \to \beta$ must be a
\emph{derived theorem} of the calculus (multi-hole replacements follow by
applying \eqref{eq:lb-context-rules} one hole at a time).

\subsection{Exposed temporal size and the cutoff translation}
\label{subsec:lb-cutoff}

\begin{definition}[Exposed temporal size and strategic ceiling]\label{def:lb-size}
Define the \emph{exposed temporal size} $e(\xi) \in \mathbb{N}$ on all primitive
state and path formulas $\xi$ inductively by
\[
\begin{aligned}
  e(p) &= e(\bot) = 0, &
  e(\neg\xi) &= e(\xi),\\
  e(\xi \land \zeta) &= e(\xi) + e(\zeta), &
  e(X\xi) &= 1 + e(\xi),\\
  e(\xi U \zeta) &= 1 + e(\xi) + e(\zeta), &
  e(\coal{C}\psi) &= 0.
\end{aligned}
\]
Thus counting resets to $0$ at every strategic boundary, so $e(\varphi) = 0$ for
every $\varphi \in \Forms(\ATL)$. Define the \emph{exposed strategic ceiling} of
any formula $\xi$ by
\[
  E(\xi) \;:=\;
  \max\Bigl(\bigl\{e(\psi) : \coal{C}\psi \text{ is a subformula of } \xi\bigr\}
            \cup \{0\}\Bigr).
\]
\end{definition}

\begin{lemma}[Exact invariance of $e$ under state substitution]
\label{lem:lb-exposed-invariant}
For every state substitution $\sigma$ and every state or path formula $\xi$,
$e(\sigma\xi) = e(\xi)$.
\end{lemma}

\begin{proof}
For every $p \in \Prop$, $\sigma(p) \in \Forms(\ATL)$ has outer state sort and
therefore satisfies $e(\sigma(p)) = 0 = e(p)$. Immediate structural induction on
$\xi$ preserves equality across $\bot, \neg, \land, X, U$, while at
$\xi = \coal{C}\psi$ both $e(\sigma\coal{C}\psi) = e(\coal{C}\sigma\psi)$ and
$e(\coal{C}\psi)$ equal $0$ regardless of $\sigma\psi$.
\end{proof}

Notice that Lemma~\ref{lem:lb-exposed-invariant} asserts invariance of $e$,
\emph{not} of $E$: $E(\sigma\xi)$ can grow arbitrarily large when $\sigma(p)$
contains deep strategic subformulas, and our argument imposes no bound on
$E(\sigma(p))$.

\begin{definition}[Syntactic cutoff translation]\label{def:lb-translation}
Fix $k \in \mathbb{N}$. Define the \emph{cutoff translation} $T_k$ simultaneously
on both sorts by setting $T_k(p) := p$, $T_k(\bot) := \bot$, commuting
homomorphically with $\neg, \land, X, U$, and setting on strategic formulas
\begin{equation}\label{eq:lb-translation}
  T_k\bigl(\coal{C}\psi\bigr) \;:=\;
  \begin{cases}
    \coal{C}(T_k\psi), & \text{if } e(\psi) \le k,\\
    \bot,              & \text{if } e(\psi) > k.
  \end{cases}
\end{equation}
For any state substitution $\sigma$, define its $k$-cutoff state substitution
$\sigma_k : \Prop \to \Forms(\ATL)$ by $\sigma_k(p) := T_k(\sigma(p))$.
\end{definition}

\begin{lemma}[Commutation with substitution and bounded fixed points]
\label{lem:lb-substitution}
For every $k \in \mathbb{N}$, every state or path formula $\xi$, and every state
substitution $\sigma$ (without a bound on its images),
\begin{equation}\label{eq:lb-translation-substitution}
  T_k(\sigma\xi) \;=\; \sigma_k(T_k\xi).
\end{equation}
Moreover, if $E(\xi) \le k$, then $T_k\xi = \xi$ identically.
\end{lemma}

\begin{proof}
We prove \eqref{eq:lb-translation-substitution} by simultaneous structural
induction on $\xi$. For $\xi = p \in \Prop$,
$T_k(\sigma(p)) = \sigma_k(p) = \sigma_k(T_k p)$; $\xi = \bot$ and the inductive
steps for $\neg, \land, X, U$ are immediate. For $\xi = \coal{C}\psi$,
Lemma~\ref{lem:lb-exposed-invariant} yields $e(\sigma\psi) = e(\psi)$, so
$T_k(\coal{C}\sigma\psi)$ and $T_k(\coal{C}\psi)$ take the \emph{exact same
branch} of \eqref{eq:lb-translation}: if $e(\psi) > k$, both sides equal
$\bot = \sigma_k(\bot)$; if $e(\psi) \le k$, the induction hypothesis on $\psi$
gives
\[
  T_k\bigl(\coal{C}\sigma\psi\bigr)
  = \coal{C}T_k(\sigma\psi)
  = \coal{C}\sigma_k(T_k\psi)
  = \sigma_k\bigl(\coal{C}T_k\psi\bigr)
  = \sigma_k\bigl(T_k\coal{C}\psi\bigr).
\]
Finally, if $E(\xi) \le k$, every strategic subformula $\coal{C}\psi$ of $\xi$
satisfies $e(\psi) \le k$, so structural induction shows $T_k\xi = \xi$.
\end{proof}

\begin{lemma}[Soundness-free derivation closure]\label{lem:lb-derivation}
Suppose every premise and conclusion $\xi$ of every rule scheme in a
state-substitution calculus $\mathsf{H}$ satisfies $E(\xi) \le k$ (allowing
theorem-level state substitution). Then for every $\theta \in \Forms(\ATL)$,
\[
  \mathsf{H} \vdash \theta
  \quad\Longrightarrow\quad
  \mathsf{H} \vdash T_k\theta.
\]
This implication is purely syntactic and assumes no semantic soundness of
$\mathsf{H}$.
\end{lemma}

\begin{proof}
Induct on the length of a derivation in $\mathsf{H}$. For any rule scheme
$\alpha_1, \ldots, \alpha_m / \beta$ of $\mathsf{H}$, the ceiling bound
$E \le k$ and Lemma~\ref{lem:lb-substitution} give $T_k\alpha_i = \alpha_i$ and
$T_k\beta = \beta$, whence
\[
  T_k(\sigma\alpha_i) = \sigma_k(T_k\alpha_i) = \sigma_k\alpha_i
  \quad (1 \le i \le m)
  \qquad\text{and}\qquad
  T_k(\sigma\beta) = \sigma_k(T_k\beta) = \sigma_k\beta.
\]
Thus applying $T_k$ line by line transforms $\sigma\alpha_1, \ldots, \sigma\alpha_m / \sigma\beta$
into $\sigma_k\alpha_1, \ldots, \sigma_k\alpha_m / \sigma_k\beta$, which is
another instance of the same rule scheme (covering $m = 0$ axioms
as well). Likewise, a theorem-level substitution step $\theta / \sigma\theta$
translates by \eqref{eq:lb-translation-substitution} to
$T_k\theta / \sigma_k(T_k\theta)$, another legal uniform-substitution step.
\end{proof}

\begin{lemma}[Closure under state-context rules]\label{lem:lb-context}
Let $\mathsf H$ be the calculus of Lemma~\ref{lem:lb-derivation} extended by
either or both of the rules in \eqref{eq:lb-context-rules}. For each rule
included, suppose the corresponding reflexivity formula is derivable in this
calculus: $p\leftrightarrow p$ for congruence and $p\to p$ for monotonicity.
Then $\mathsf H\vdash\theta$ implies $\mathsf H\vdash T_k\theta$.
\end{lemma}

\begin{proof}
Represent a single-hole state context $K[-]$ as $K[q]$ for a fresh propositional
variable $q \in \Prop$ not occurring in $K$. Applying $T_k$ to $K[q]$ produces
$T_k(K[q])$, in which $q$ occurs either \emph{once} (if every strategic scope in
$K$ enclosing $q$ has exposed size $\le k$) or \emph{zero times} (if some
strategic scope enclosing $q$ has exposed size $> k$ and is collapsed to $\bot$).
For any $\alpha \in \Forms(\ATL)$, letting $\sigma$ send $q \mapsto \alpha$ and
fix all other variables, \eqref{eq:lb-translation-substitution} yields
\begin{equation}\label{eq:lb-context-translation}
  T_k(K[\alpha]) \;=\; (T_k K)[T_k\alpha],
\end{equation}
where $(T_k K)[-]$ denotes the resulting single-hole context in the first case
and a constant state formula $\chi := T_k(K[q])$ independent of $\alpha$ in the
second case.

In the first case, because $T_k$ commutes strictly with $\neg$ above any
surviving node and only replaces certain hole-disjoint subformulas by $\bot$,
the number of primitive $\neg$ symbols enclosing the surviving hole in $T_k K$
is identical to that in $K$; hence syntactic positivity is preserved, and the
translated step $(T_k\alpha \leftrightarrow T_k\beta) / ((T_k K)[T_k\alpha] \leftrightarrow (T_k K)[T_k\beta])$
(respectively with $\to$ and $T_k K^{+}$) is a legal instance of
\eqref{eq:lb-context-rules}. In the second case, the hole vanishes and the
translated conclusion reduces to $\chi \leftrightarrow \chi$ (respectively
$\chi \to \chi$), which is immediately derivable from $p \leftrightarrow p$
(respectively $p \to p$) by theorem-level state substitution $p \mapsto \chi$.
\end{proof}

\begin{remark}[The reflexivity hypothesis]\label{rem:lb-reflexivity}
The proof uses reflexivity exactly when the cutoff removes the hole.
Adding reflexivity as an axiom may change theorem-soundness, since a rule with a previously underivable premise might then become applicable.
In the incompleteness argument below, weak completeness itself gives the
required reflexivity theorems.
\end{remark}

\subsection{A valid formula beyond the cutoff}
\label{subsec:lb-underivability}

\begin{theorem}[Incompleteness of bounded rule schemes under state substitution]\label{thm:lb-main}
Let $\mathsf H$ be a state-substitution calculus with theorem-level substitution.
Suppose every premise and conclusion $\xi$ in its rule schemes satisfies
$E(\xi)\le k$. The family of schemes may be infinite.
\begin{enumerate}[label=(\alph*)]
\item If $\mathsf{H}$ is theorem-sound, then the valid formula
  $w_k := \coal{\varnothing}X^{k+1}\top$ satisfies
  \[
    \models \coal{\varnothing}X^{k+1}\top
    \qquad\text{and}\qquad
    \mathsf{H} \not\vdash \coal{\varnothing}X^{k+1}\top.
  \]
\item In the extension by the state-context rules \eqref{eq:lb-context-rules},
  $w_k$ is underivable provided that the extended calculus is theorem-sound
  and derives the corresponding instances $p\leftrightarrow p$ and $p\to p$.
\item Without assuming reflexivity in advance, no calculus in either format can
  be simultaneously theorem-sound and weakly complete for standard $\ATL$.
\end{enumerate}
\end{theorem}

\begin{proof}
In every total CGS, nonempty action sets generate infinite outcome paths, and
every path satisfies $\top = \neg\bot$ after $k + 1$ steps. Hence
$\models w_k$. On the other hand, $e(X^{k+1}\top) = k + 1 + e(\neg\bot) = k + 1 > k$,
so Definition~\ref{def:lb-translation} gives $T_k(w_k) = \bot$. If
$\mathsf{H} \vdash w_k$, Lemma~\ref{lem:lb-derivation} (for~(a)) or
Lemma~\ref{lem:lb-context} (for~(b)) yields $\mathsf{H} \vdash \bot$,
contradicting theorem-soundness since $\not\models \bot$. For~(c), if
$\mathsf{H}$ were both theorem-sound and weakly complete, weak completeness
would derive the valid formulas $p \leftrightarrow p$, $p \to p$, and $w_k$,
reducing immediately to~(a) or~(b) and yielding the same contradiction.
\end{proof}

\begin{corollary}[Finite axiomatization by state substitution]
\label{cor:lb-finite}
Over any fixed finite nonempty agent set $\Ag$, no proof system generated by
finitely many state-formula rule schemes, theorem-level uniform state
substitution, arbitrary state-context congruence, and syntactically positive
state-context monotonicity \eqref{eq:lb-context-rules} is both theorem-sound and
weakly complete for standard $\ATL$.
\end{corollary}

\begin{proof}
Expand any schematic coalition metavariables over the finitely many subsets of
$\Ag$, let $k := \max\bigl(\{0\} \cup \{E(\xi) : \xi \text{ is a premise or conclusion of a rule scheme}\}\bigr) < \infty$,
and apply Theorem~\ref{thm:lb-main}(c). This proves
Theorem~\ref{thm:main-negative}.
\end{proof}

\begin{remark}[Extension to $\bot$-free primitive presentations]
\label{rem:lb-bot-free}
Corollary~\ref{cor:lb-finite} remains valid even if $\bot$ is omitted from the
primitive grammar \eqref{eq:atl-grammar}. Given a theorem-sound, weakly complete
$\bot$-free calculus $\mathsf{H}_0$, form $\mathsf{H}$ by adjoining $\bot$
purely syntactically to the language and substitution domain without adding any
new rule schemes. Any finite derivation $\mathcal{D}$ in $\mathsf{H}$ mentions only
finitely many original rule schemes, lines, and relevant substitution images. Pick
a variable $q \in \Prop$ fresh for all of them and apply the translation $B$
replacing every occurrence of $\bot$ by $q \land \neg q$. Setting
$\sigma^B(p) := B(\sigma(p))$ on relevant variables, $\sigma^B(q) := q$, and
$\sigma^B(r) := r$ elsewhere ensures $B(\sigma\theta) = \sigma^B(B\theta)$ on
every step of $\mathcal{D}$ and preserves context polarity, converting
$\mathcal{D}$ into a valid derivation of $B(\theta)$ in $\mathsf{H}_0$. Because
$q \land \neg q$ is identically false, theorem-soundness of $\mathsf{H}_0$
implies $\models B(\theta)$ and hence $\models \theta$, proving that
$\mathsf{H}$ is theorem-sound. Meanwhile, weak completeness of $\mathsf{H}_0$
derives $\coal{\varnothing}X^{k+1}(p \lor \neg p)$ as well as $p \leftrightarrow p$
and $p \to p$ in $\mathsf{H}_0$ (and hence in $\mathsf{H}$, where uniform
substitution extends reflexivity to formulas containing $\bot$). Applying
Lemma~\ref{lem:lb-context} to $\coal{\varnothing}X^{k+1}(p \lor \neg p)$ in
$\mathsf{H}$ derives $\bot$, contradicting theorem-soundness of $\mathsf{H}$.
\end{remark}

\subsection{Cutoff semantics and noncompactness}
\label{subsec:lb-noncompact}

The syntactic cutoff $T_k$ admits an illuminating semantic counterpart. On any
standard CGS $\mathcal{M}$, define the \emph{$k$-cutoff satisfaction relation}
$\mathcal{M}, \cdot \models_k \xi$ on states and paths by
$\mathcal{M}, \cdot \models_k \xi \iff \mathcal{M}, \cdot \models T_k\xi$. Its
Boolean and temporal clauses coincide with standard $\ATL$, while its strategic
clause truncates exposed scopes beyond $k$:
\begin{equation}\label{eq:lb-cutoff}
\begin{split}
  \mathcal{M}, s \models_k \coal{C}\psi
  \quad\Longleftrightarrow\quad
  &e(\psi) \le k \text{ and there exists a } C\text{-strategy } f_C\\
  &\text{such that } \mathcal{M}, \pi \models_k \psi
  \text{ for all } \pi \in \Out(s, f_C).
\end{split}
\end{equation}
Given a state substitution $\sigma$, modifying only the valuation of
$\mathcal{M}$ to $V_k^\sigma(p) := \{s \in S : \mathcal{M}, s \models_k \sigma(p)\}$
produces a CGS $\mathcal{M}_k^\sigma$ on the same game frame satisfying the
unrestricted simultaneous substitution lemma
$\mathcal{M}, \cdot \models_k \sigma\xi \iff \mathcal{M}_k^\sigma, \cdot \models_k \xi$
via \eqref{eq:lb-translation-substitution}, and agreeing with standard semantics
pointwise whenever $E(\xi)\le k$, since then $T_k\xi=\xi$.
For bounded rule schemes, Lemma~\ref{lem:lb-derivation} and theorem-soundness
imply cutoff-validity of every theorem: if $\mathsf H\vdash\theta$, then
$\mathsf H\vdash T_k\theta$, so $\models T_k\theta$. For the calculus with
context rules the same argument uses Lemma~\ref{lem:lb-context}, including
its reflexivity hypotheses.

\begin{remark}[Scope of the obstruction]\label{rem:lb-scope}
The rule schemes of the $\ATLplain$ axiomatization in \cite{GvD06} have bounded
exposed size. A rule with a metavariable ranging over arbitrary path formulas
falls outside Definition~\ref{def:lb-scheme}. Each fixed rule
$p/\coal{\varnothing}X^m p$ is a state-formula rule scheme, but the family over all $m$
has no uniform bound on its ceiling. State-context congruence, by comparison, starts with an
equivalence of state formulas, and the cutoff preserves this rule by
Lemma~\ref{lem:lb-context}. The witness $w_k$ already belongs to the universal
fragment of $\CTL$. Its underivability depends only on the substitution format.
\end{remark}

The preceding theorem concerns derivations of valid formulas from no premises.
An independent example concerns strong completeness for consequence from
arbitrary sets of premises.

\begin{proposition}[Noncompactness of $\ATL$]\label{prop:lb-noncompact}
Standard $\ATL$ satisfiability fails compactness, already in the
$\{\coal{\varnothing}, \coal{\Ag}\}$ sublanguage. Consequently, no sound
finitary consequence relation (whose derivations inspect only finitely many
premises) can be strongly complete for local $\ATL$ consequence $\Gamma \models \varphi$
from infinite state-formula premise sets $\Gamma$.
\end{proposition}

\begin{proof}
Writing $A\psi := \coal{\varnothing}\psi$ and $E\psi := \coal{\Ag}\psi$, let
$\Gamma := \{AX^n p : n=0,1,2,\ldots\} \cup \{EF\neg p\}$. Together,
$\{AX^n p : n \in \mathbb{N}\}$ forces $p$ to hold at every position of every
outcome path, contradicting $EF\neg p$. Yet any finite subset
$\Gamma_0 \subseteq \Gamma$ mentions exponents bounded by some $N \in \mathbb{N}$,
and is satisfied at state $0$ of a deterministic linear chain
$0 \to 1 \to \cdots \to N+1 \circlearrowleft$ where $p$ holds on $\{0, \ldots, N\}$
and fails at $N+1$. Any sound finitary derivation of $\bot$ from $\Gamma$ would
use a finite $\Gamma_0 \subseteq \Gamma$, a contradiction.
\end{proof}

\section{Examples and fragments}
\label{sec:examples}

The first example tracks one residual along a complete refutation. The next
two separate acceptance of each outcome from a uniform choice of its witness.
For a pure safety or co-safety objective, the residual itself supplies a
simpler acceptance test.

\subsection{A cyclic refutation for a mixed objective}
\label{subsec:ex-mixed}

Fix a coalition $C\subseteq\Ag$ and consider
$\eta := \coal{C}(Fp \land G\neg p)$, where $\psi := (\top U p) \land (\bot R \neg p)$
combines a least fixed-point liveness conjunct $u_0 = \top U p$ ($\mu(\psi)=\{u_0\}$)
with a greatest fixed-point safety conjunct $v_0 = \bot R \neg p$ ($\nu(\psi)=\{v_0\}$)
over $B_o=\{p\}$.

Before the first occurrence of $p$, the residual is $\psi$. Reading the empty
type $t_\varnothing=\varnothing$ leaves $u_0$ and $v_0$ unchanged. Reading
$t_p=\{p\}$ sends $v_0$ to $\bot$, so the residual becomes $\bot$ and remains
there. The events distinguish these two cases.
\begin{itemize}
\item At the first $t_p$, $z_\varnothing$ is already $\bot$ and the
  $v_0$ conjunct of $z_{\{u_0\}}$ has derivative $\bot$. Both registers reset
  to $\bot$ on this and every subsequent step, so both failure events recur.
\item On $t_\varnothing^\omega$, $V_\varnothing\psi\equiv_\prop\bot$ and
  $b_\varnothing$ is emitted at every step. For $M=\{u_0\}$ and either $N$,
  the search starts at $F(T_Nu_0)=F(Fp)$. Its derivative on the first empty
  type is $Fp\lor F(Fp)$, which is fixed by every subsequent empty type and
  is distinct from $\top$ in the Boolean quotient. Thus $g_{u_0,N}$ never
  occurs.
\end{itemize}
Form a finite cyclic derivation graph by placing one prestate node
$\{K^{+}_{o,r,h}\}$ for every reachable record $(r, h) \in \mathcal{R}_o$,
applying saturation \eqref{eq:cyclic-saturation} to obtain the two consistent
type branches ($t_\varnothing$ and $t_p$), and applying \eqref{eq:C1} ($k=1$) to
the single positive modality $\Pos{C} K^{+}_{o, \partial_t r, u_o(h, t)}$ on
each branch, routing its outgoing edge back to the unique prestate copy matching
the \emph{full annotated state} $(\partial_t r, u_o(h, t))$.

Every infinite branch through this finite graph induces an infinite type word
$w \in \{t_\varnothing, t_p\}^\omega$ and a single continuous trace through
source $o$: if $t_p$ ever occurs, $b_\varnothing$ and $b_{\{u_0\}}$ recur
infinitely often. If $w = t_\varnothing^\omega$, $b_\varnothing$ recurs
infinitely often while $g_{u_0, \varnothing}$ and $g_{u_0, \{v_0\}}$ never
occur. In either case $\mathcal{A}_\psi$ fails on $w$, so by
Theorem~\ref{thm:ledger-correct} and Lemma~\ref{lem:ledger-lar} the maximum
infinitely recurring LAR priority along the trace is odd. Hence every infinite
branch carries a bad trace. Each back-edge in this refutation returns to
the full pair $(r,h)$. The residual $r=\psi$ may recur before the pair does.

\subsection{Different witnesses on different outcomes}
\label{subsec:ex-disjunction}

Consider a two-branch environment-controlled CGS ($A := \coal{\varnothing}$) in
which root $s_0$ transitions via opposing moves either to an absorbing state
$s_p$ (with $s_p \models p \land \neg q$) or to an absorbing state $s_q$ (with
$s_q \models \neg p \land q$). At $s_0$,
\[
  \mathcal{M}, s_0 \models A(GFp \lor GFq),
  \qquad\text{yet}\qquad
  \mathcal{M}, s_0 \models \neg AGFp \;\land\; \neg AGFq.
\]
For $\psi=GFp\lor GFq$, write $u_p=Fp$ and $u_q=Fq$ for its two
until nodes. With $N=\varnothing$, the two outcomes admit the respective
witnesses $M=\{u_p\}$ and $M=\{u_q\}$. No pair works on both outcomes.
If $u_p\in M$, the recurrence requirement $GF(T_Nu_p)=GF(Fp)$ fails on
the $q$-tail. The symmetric argument rules out $u_q\in M$. For the
remaining choice $M=\varnothing$, both $V_M(GFp)$ and $V_M(GFq)$ have
empty language. Indeed, a derivative of $GFp$ is always either $GFp$ or
$Fp\land GFp$, according to the prefix, and the same holds with $q$ in
place of $p$. Thus $V_\varnothing r_i$ fails at every position on both outcomes.

\subsection{A persistence objective with no online choice of witness}
\label{subsec:ex-online}

Consider a three-state environment-controlled CGS with states $\{a, b, c\}$,
valuation $a \models p$, $b \models \neg p$, $c \models p$, and environment
transitions $a \to a$ or $b$, $b \to c$, and $c \to c$. Every infinite path from
$a$ is either $a^\omega$ or $a^k b c^\omega$ ($k \ge 1$), so every path from $a$
satisfies $FGp$ and $\mathcal{M}, a \models \coal{\varnothing}FGp$.

A partial nondeterministic B\"uchi automaton for $FGp$ waits in a
nonaccepting state, then guesses a position from which $p$ always holds.
The accepting state has a loop on $p$ and no transition on $\neg p$.
Each individual outcome has an accepting run. A single online choice of
the guess cannot succeed on every outcome. On $a^\omega$ a resolver must
commit after some prefix $a^k$. The same prefix can be followed by $b$,
where $p$ fails. Thus every outcome admits a successful guess, while every
resolver fails on some outcome. In the deterministic ledger the trial for
$Gp$ records a failure on visiting $b$ and then restarts. Every outcome has
only finitely many such failures.

\subsection{Safety and co-safety objectives}
\label{subsec:ex-safe-cosafe}

Suppose that each source, with its nested state tests frozen, belongs to the
positive $X,U$ fragment or to the positive $X,R$ fragment. In this case
only the ordinary residual is needed. Before unfolding, replace a positive
label with residual $\top$ or $\bot$ by that constant. For a negative
label use the opposite constant. These terminal clauses apply also when the
initial residual is constant. Assign priorities to the remaining labels as
follows.
\begin{itemize}
\item For a pure co-safe source $\psi$ ($X, U$ only), Lemma~\ref{lem:ledger-prefix}(a)
  shows that $w \models \psi$ if and only if the ordinary residual stream $r_i$
  eventually reaches $\top$. Hence a positive label $\coal{C}r$ needs only the
  ordinary residual $r$ with constant odd unfolding priority $1$ (any infinite
  trace that never discharges $r$ to $\top$ is bad), while a negative label
  $\neg\coal{C}r$ carries constant even priority $2$.
\item Dually, for a pure safety source $\psi$ ($X, R$ only),
  Lemma~\ref{lem:ledger-prefix}(b) shows that $w \models \psi$ if and only if
  $r_i$ never collapses to $\bot$. Hence a positive label $\coal{C}r$ carries
  constant even unfolding priority $2$, while a negative label $\neg\coal{C}r$
  carries constant odd priority $1$.
\end{itemize}
Nested state tests start their own lower-depth sources. The specialization
therefore allows arbitrary strategic nesting and Boolean combinations of state
formulas with these objectives. A source mixing safety and co-safety
subformulas, such as $Fp\land Gq$, is covered by the general construction.

\section{Proof certificates and size bounds}
\label{sec:discussion}

\subsection{Checking a cyclic proof}
\label{subsec:disc-certificates}

A certificate consists of a finite rooted bipartite graph, the prestate and
saturation labels at its vertices, and the indicated coalition rule instance
at each saturated vertex. Given the root formula, one checks the certificate
as follows.
\begin{enumerate}[label=(\arabic*)]
\item Reconstruct the annotated syntax graph. Check the root, the labels,
  and the outgoing edges of each vertex against
  Definition~\ref{def:cyclic-derivation}. At a prestate there must be one edge
  for each consistent expansion. At a saturated vertex check the selected
  modal occurrences, the coalition side conditions, and the exact set of
  target arguments.
\item Compute the colored trace relations from the selectors, the static paths,
  and the selected modal occurrences by \eqref{eq:cyclic-triple}. Check that
  every infinite branch admits a bad tail trace. This is language inclusion
  for finite $\omega$-automata, as in Lemma~\ref{lem:cyclic-search}.
\end{enumerate}

\subsection{Size of the annotation space}
\label{subsec:disc-size}

Let a strategic source objective $\psi$ have $n$ DAG subformula nodes (including
its frozen state tests). Then $|\mu(\psi)| + |\nu(\psi)| \le n$, so there are at
most $2^n$ subsets $M$ or $N$, at most $2^n + n 2^n = (n+1)2^n = 2^{O(n)}$
parallel registers in Definition~\ref{def:formula-ledger}, and
$m = |E_{\#}| = 2^{O(n)}$ symbols in the clock-augmented event alphabet. The
source basis, each $B^{(z)}_M$, and the subformula bases of
$F(T_N u)$ and $G(V_M v)$ all contain $O(n)$ atoms, so each single register assumes at
most $2^{2^{O(n)}}$ positive Boolean equivalence classes. Taking the Cartesian
product over $2^{O(n)}$ registers yields at most
\[
  \bigl(2^{2^{O(n)}}\bigr)^{2^{O(n)}}
  \;=\;
  2^{2^{O(n)} \cdot 2^{O(n)}}
  \;=\;
  2^{2^{O(n)}}
\]
normalized ledger tuples. Multiplication by $m!$ event permutations and at
most $2m+1$ stored priorities still gives a bound of $2^{2^{O(n)}}$ on
$|\mathcal R_o|$. For an input of length $n$ counting occurrences, there are
at most $n$ sources. A body contains at most $2^n$ guarded alternatives, each
of size $O(n)$ with pointers to shared labels. The same doubly exponential
upper bound therefore holds for $|\mathcal V_\eta|$.

The set of all candidate prestates has size $2^{|\mathcal V_\eta|}$. One can
enumerate the finite expansion records and coalition choices, then
determinize the automaton for bad tail traces in Lemma~\ref{lem:cyclic-search}.
For the latter step, a nondeterministic B\"uchi automaton guesses a tail, a
trace position, and an odd priority $j$. It follows trace edges with color at
most $j$ and requires infinitely many occurrences of $j$. Its state space is
polynomial in the number of positions and priorities. Standard B\"uchi
determinization, followed by solving the finite product game, gives an
elementary upper bound for proof search and model extraction
\cite[Section~5]{CKP11}. Schewe's optimal decision bound for
satisfiability is $\mathrm{2EXPTIME}$ \cite{Sch08}.
\subsection{Open questions}\label{subsec:disc-open}

Can proof search be organized so that the cyclic calculus attains the known
$\mathrm{2EXPTIME}$ decision bound? This would require controlling the number
of reachable expansion records and the cost of checking traces together.
A related question is how much deterministic memory a proof label needs in
order to retain its original-language residual. The cutoff in
Theorem~\ref{thm:main-negative} gives no quantitative lower bound for such
annotations.

The completeness argument extracts a model from a winning strategy. A
syntactic transformation eliminating cuts from a calculus extended by a cut
rule would give a different proof of cut admissibility. The derivative,
register, and trace definitions also give finite objects on which to base a
formal verification of the calculus.
\appendix
\section{Checking the ledger on lassos}
\label{app:verification}

The accompanying Python program checks the temporal construction on ultimately
periodic words $uv^\omega$, where $v$ is nonempty. It compares the truth of
each objective on the finite successor graph of the lasso with the result of
the register construction. On the finite graph it computes least fixed points
for until and greatest fixed points for release. For the register construction
it iterates the pair consisting of the lasso position and the register tuple
until that pair repeats. It checks both the recurrent events on the cycle and
the parity record on the resulting event lasso against the fixed-point answer.

The suite uses twenty objectives over $\{p,q\}$, including $GFp\land FGq$,
$G(p\to Fq)$, and nested until and release formulas. For each objective it
enumerates every lasso with prefix length zero or one and period length one,
two, or three. The four-letter alphabet gives
$(1+4)(4+4^2+4^3)=420$ such lassos. A further 200 seeded samples per objective
have prefix lengths at most five and periods of length at most six.
A separate check applies the parity record to five recurrence predicates on
three events. The eight possible event sets give
$(1+8)(8+8^2+8^3)=5{,}256$ lassos per predicate.

All 12,400 formula cases and all 26,280 event-predicate cases agree with the
direct evaluations. The program specifies the twenty objectives and fixes the
random seed at 20261208. To reproduce the tests, run the following command
from the source directory with Python~3.10 or later.
\begin{center}
\texttt{python3 anc/atl\_formula\_ledger.py}
\end{center}

\printbibliography
\end{document}